\documentclass[10pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[paperwidth=6.69in,paperheight=9.61in,textwidth=5in,textheight=7.7in,centering,headheight=12pt,headsep=12pt,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\IfFileExists{newtxtext.sty}{%
  \IfFileExists{newtxmath.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}%
}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{setspace}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}

\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\pdeg}{\operatorname{pdeg}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\shorttitle}{Collision-Time Discriminants}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {2.6ex \@plus .6ex \@minus .2ex}%
  {1.3ex \@plus .2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {2.2ex \@plus .5ex \@minus .2ex}%
  {1.0ex \@plus .2ex}%
  {\normalfont\normalsize\bfseries\itshape}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {1.8ex \@plus .4ex \@minus .2ex}%
  {.8ex \@plus .2ex}%
  {\normalfont\normalsize\itshape}}
\renewcommand{\@maketitle}{%
  \newpage\null\vskip 1.2em%
  \begin{center}%
    {\fontsize{10}{12}\selectfont\bfseries \@title\par}%
    \vskip 1.35em%
    {\fontsize{8}{10}\selectfont \@author\par}%
  \end{center}%
  \vskip 1.25em}
\renewenvironment{abstract}{%
  \begin{list}{}{\leftmargin=1.5pc\rightmargin=1.5pc\topsep=0pt\parsep=0pt}%
  \item\relax\fontsize{8}{10}\selectfont}{\end{list}}
\makeatother
\selectfont

\hypersetup{
  pdftitle={Collision-Time Discriminants for Polynomial Heat Flow and Rational Burgers Flows: Generic Recovery and Singular Inverse Moduli},
  pdfauthor={Seokho Jin},
  pdfkeywords={inverse problems, viscous Burgers equation, polynomial heat flow, pole-fusion times, exact reconstruction, inverse stability, collision-time discriminants}
}

\title{Collision-Time Discriminants for Polynomial Heat Flow\\
and Rational Burgers Flows:\\
Generic Recovery and Singular Inverse Moduli}
\author{%
\normalfont Seokho Jin\\[0.45em]
\itshape Department of Mathematics, Chung-Ang University, Seoul 06974, Republic of Korea\\
\itshape E-mail: \href{mailto:archimed@cau.ac.kr}{\nolinkurl{archimed@cau.ac.kr}}
}
\date{}

\begin{document}
\pagestyle{myheadings}
\markboth{S. Jin}{\shorttitle}
\thispagestyle{plain}
\maketitle

\begin{abstract}
We study the recovery of a centered monic polynomial from the complete
multiset of complex times at which its zeros collide under the heat equation,
counted with multiplicity but without the collision locations or root labels.
For each fixed degree \(N\ge3\), this record generically determines the initial
polynomial up to \(P(z)\mapsto(-1)^NP(-z)\), and successive quadratic equations
generate all compatible candidates. An explicit multiplicity criterion yields
local Lipschitz recovery in the matching distance on collision times, even at
certain repeated records. Near singular records, inverse stability depends on
whether errors are measured in the collision times or in the coefficients of
the monic polynomial having those times as its roots. For coefficient data, we
obtain sharp uniform H\"older exponents \(1/3\) and \(1/4\) on bounded sets in
degrees four and five. We also determine optimal fixed-source estimates at
Hermite profiles, where all collision times coincide, and give higher-degree
obstructions. The Cole--Hopf transformation transfers the inverse estimates to
a normalized finite-dimensional class of rational viscous Burgers flows on
compact pole-free spacetime sets. For compact families of real initial
polynomials of even degree \(N\ge4\) that are positive on the real axis, we
additionally prove a weighted bi-Lipschitz comparison between initial
coefficients and complete real forward trajectories, with sharp
\(t^{-3/2}\) decay of solution differences.
\end{abstract}

{\fontsize{8}{10}\selectfont

\par}

\section{Introduction}

The initial polynomial determines the motion of its zeros under the heat
equation and, in particular, the times at which collisions occur. We ask the
converse question using only these times: how much of the initial polynomial
can be recovered when the collision locations and all root labels are
discarded? The degree is fixed, time is allowed to be complex, and the record
includes every collision time with its multiplicity.

We work with centered monic polynomials, fixing the leading coefficient and
removing the common spatial translation, neither of which collision times can
detect. Negating all spatial zeros remains invisible to the record. We prove
that this is the only generic ambiguity and give a finite reconstruction
procedure. The quantitative problem is subtler: repeated collision times need
not prevent local recovery, while near singular records the optimal inverse
estimate depends both on how data errors are measured and on whether one or
both initial polynomials vary.

Polynomial heat evolution and its zero dynamics have a classical description
\cite{Choodnovsky1977,Calogero1978}; forward heat-flow structure, high-degree
asymptotics, and random zeros are studied in
\cite{Sokal2023,HallHo2025,HallHoJalowyKabluchko2025}.
Here the unknown is the initial polynomial, not its subsequent zero motion.
The constraint imposed by the heat equation is central: the time record is
not the discriminant of an arbitrary polynomial family, but of one determined
by a single initial polynomial.

\subsection*{The observation and its unavoidable symmetry}
Let
\[
 \mathcal P_N
 =\left\{P(z)=z^N+\sum_{j=2}^N b_jz^{N-j}:
 (b_2,\ldots,b_N)\in\C^{N-1}\right\}
\]
be the space of centered monic polynomials of degree \(N\ge2\), and put
\(M=\binom N2\). For \(P\in\mathcal P_N\), define
\begin{equation}\label{eq:intro-heat}
 \begin{aligned}
 F_P(z,t)
 &=e^{t\partial_z^2/2}P(z)
   =\sum_{k=0}^{\lfloor N/2\rfloor}
      \frac{t^k}{2^k k!}P^{(2k)}(z),\\
 (F_P)_t&=\tfrac12(F_P)_{zz},\qquad F_P(z,0)=P(z).
 \end{aligned}
\end{equation}
The finite expansion makes \(F_P\) a polynomial in \((z,t)\in\C^2\).
Thus complex collision times give a finite algebraic record of this evolution.
For each fixed \(t\), let \(z_1(t),\ldots,z_N(t)\) be the spatial zeros,
counted with multiplicity. The time discriminant is
\begin{equation}\label{eq:intro-record}
 D_P(t)=\Disc_zF_P(\cdot,t)
       =\prod_{1\le i<j\le N}\bigl(z_i(t)-z_j(t)\bigr)^2.
\end{equation}
This product is independent of the root enumeration, and \(D_P(t)=0\)
precisely at a collision. Its zero multiset
\(\mathcal T(P)=\{\tau_1(P),\ldots,\tau_M(P)\}\), with zero multiplicities,
is our observation. Neither the collision locations nor the participating
pairs are supplied.

The degree of \(D_P\) is \(M\), and its leading coefficient
\(\kappa_N\ne0\) depends only on \(N\); see Section~\ref{sec:setup}.
We also use the coefficient representation
\begin{equation}\label{eq:intro-normalized-record}
 D_P(t)=\kappa_N\bigl(t^M+c_1(P)t^{M-1}+\cdots+c_M(P)\bigr),
 \qquad \mathcal C_N(P)=(c_1(P),\ldots,c_M(P)).
\end{equation}
The time multiset \(\mathcal T(P)\) and the vector \(\mathcal C_N(P)\)
determine one another. Their natural distances, however, need not be
bi-Lipschitz equivalent near a multiple time. We write
\(d_{\mathrm{time}}(P,Q)\) for the smallest possible maximum displacement
when all \(M\) collision times are matched with multiplicity. Source
coefficient errors use
\(\|P-Q\|_\infty=\max_{2\le j\le N}|b_j(P)-b_j(Q)|\).

The involution
\begin{equation}\label{eq:intro-halfturn}
 (\iota P)(z)=(-1)^NP(-z)
\end{equation}
negates all spatial zeros and preserves \(D_P\). We call it the
\emph{half-turn}. The first question is whether any ambiguity remains after
identifying \(P\) with \(\iota P\). The number of observed times alone does
not settle this question: the observation is nonlinear, its coefficients
satisfy algebraic relations, and it has this unavoidable symmetry.

\subsection*{Recovery from the time record}
Here \emph{generic} means over a nonempty Zariski-open subset of the record
image \(\mathcal C_N(\mathcal P_N)\), that is, outside a proper algebraic
exceptional subset of that image. A source is \emph{full rank} if
\(\operatorname{rank}D\mathcal C_N(P)=N-1\): no nonzero first-order change
of its coefficients leaves all record coefficients unchanged.

\begin{theorem}[Recovery from collision times]\label{thm:intro-triangular}
For each \(N\ge3\), every record over a nonempty Zariski-open subset of
\(\mathcal C_N(\mathcal P_N)\) has exactly two distinct preimages
\(P,\iota P\), and both sources are full rank.
For any proposed complete record, all compatible centered monic sources are
obtained by \(N-2\) successive scalar quadratic equations, followed by tests
against the remaining record coefficients. There are at most \(2^{N-2}\)
source candidates and at most \(2^{N-3}\) half-turn orbit candidates.
\end{theorem}

Thus loss of the collision locations and labels does not introduce a generic
ambiguity beyond the half-turn. The finite procedure applies also to
exceptional records, but the two-source assertion is generic; unrestricted
separation of exceptional fibers in all degrees is not claimed.
The reconstruction mechanism is described below and proved in
Section~\ref{sec:triangular}; generic separation is proved in
Section~\ref{sec:generic}.

The cubic case already distinguishes uniqueness from stability. If
\(P(z)=z^3+b_2z+b_3\), then
\[
 F_P(z,t)=z^3+(b_2+3t)z+b_3,
 \qquad D_P(t)=-4(b_2+3t)^3-27b_3^2.
\]
The normalized record determines \(b_2\), and the time translation
\(t=s-b_2/3\) leaves the monic record \(s^3+b_3^2/4\). Hence \(P\) is
determined up to \(b_3\mapsto-b_3\). At \(b_3=0\), however, coefficient
errors in the record produce square-root-order source errors, with sharp
inverse exponent \(1/2\). Recovery in the collision-time matching distance
remains Lipschitz on bounded source sets; see Example~\ref{ex:cubic}.
The example separates whether the initial polynomial is determined from how
sensitively it depends on the chosen representation of the record.

\subsection*{Local recovery through repeated collision times}
A multiple zero of \(D_P\) is a degeneracy of the observed time record.
It need not be a degeneracy of the map \(P\mapsto\mathcal C_N(P)\).
To quantify this distinction, call a record \emph{squarefree} if its times
are all simple, and define its \emph{repeated-time mass} by
\[
 \mathfrak r(P)=\sum_{T:\,D_P(T)=D'_P(T)=0}\ord_{t=T}D_P(t).
\]
Here \(\ord_{t=T}D_P\) is the zero multiplicity: a repeated time of
multiplicity \(k\) contributes \(k\), not \(k-1\).

\begin{theorem}[Local recovery at repeated records]\label{thm:intro-generic}
Let \(N\ge3\), and put
\[
 h_3=3,\qquad h_4=4,\qquad
 h_N=\left\lceil\frac{3(N-1)}2\right\rceil\quad(N\ge5).
\]
Every source whose record is squarefree is full rank, and more generally
\[
 \mathfrak r(P)<h_N
 \quad\Longrightarrow\quad
 \operatorname{rank}D\mathcal C_N(P)=N-1.
\]
For every full-rank source \(P_0\), there are a neighborhood \(U\ni P_0\)
on which \(\mathcal C_N\) is injective with a single-valued inverse on
\(\mathcal C_N(U)\), and \(C_U<\infty\) such that
\[
 \|P-Q\|_\infty\le C_U\,d_{\mathrm{time}}(P,Q),\qquad P,Q\in U.
\]
\end{theorem}

The multiplicity criterion is sufficient, not an asserted characterization
of all full-rank sources. Its content is that certain repeated times are
compatible with local Lipschitz recovery. The proof works with the record
coefficients and does not require the repeated times to have separate
holomorphic labels. The rank criterion and the local inverse estimate are
proved in Section~\ref{sec:generic}.

\subsection*{Sharp stability near singular records}
To measure source errors without choosing a representative, set
\[
 d_\iota(P,Q)=\min\{\|P-Q\|_\infty,\|P-\iota Q\|_\infty\}.
\]
We compare it either with \(d_{\mathrm{time}}(P,Q)\) or with
\(\|\mathcal C_N(P)-\mathcal C_N(Q)\|_\infty\).
An estimate
\[
 d_\iota(P,Q)\le C\,d_{\mathrm{data}}(P,Q)^\alpha
\]
is called \emph{pointed} when one source is fixed and \emph{two-point}
when both vary. These are different questions: the leading observation
changes of two varying sources can cancel. The sharp coefficient-data
estimates are complete in degrees four and five.

\begin{theorem}[Sharp coefficient-data stability]\label{thm:intro-stability}
For \(N=4,5\) and every \(R\ge1\), there is a constant \(C_R<\infty\)
such that
\[
 d_\iota(P,Q)\le C_R
 \|\mathcal C_N(P)-\mathcal C_N(Q)\|_\infty^{\alpha_N},
 \qquad \alpha_4=\tfrac13,\quad\alpha_5=\tfrac14,
\]
whenever the two initial coefficient vectors have norm at most \(R\).
These exponents are optimal.
\end{theorem}

The maximally collapsed records arise from the family
\[
 K_N(\cdot,s)=e^{s\partial_z^2/2}z^N,\qquad
 D_{K_N(\cdot,s)}(t)=\kappa_N(t+s)^M,\qquad s\in\C.
\]
Thus all \(M\) collision times coincide at \(-s\); we call these
\emph{Hermite profiles}. In degree five, no exponent larger than \(1/4\)
is valid near \(K_5(\cdot,-\tau)\), \(\tau>0\), even when both initial
polynomials have five distinct real roots.
Subsections~\ref{q4:sec:quartic} and \ref{q5:sec:quintic} prove the sharp
bounds, including their exceptional-source cases.

For each fixed Hermite profile of degree \(N\ge3\), the optimal pointed
coefficient-data exponent is \(1/2\). With collision-time data, the optimal
pointed exponent is \(1\) on the full coefficient space and \(3/2\) when
\(b_2=Ms\) is held fixed, thereby removing the heat-translation direction.
The last exponent concerns one fixed source on that affine slice, not two
arbitrary varying sources. The weighted collision-radius theorem in
Section~\ref{sec:stability} compares the parabolic size of the initial
coefficients with the largest collision time and supplies these timing laws.

The higher-degree results have a different status. For every \(N\ge5\),
explicit pairs rule out a uniform coefficient-data two-point exponent above
\(1/4\); in degree six, a further pair rules out every exponent above
\(2/9\). These are \emph{upper obstructions}: they do not establish an
estimate at the stated endpoint. In particular, a matching sextic lower
bound is not proved. See Subsections~\ref{sec:fourth-order} and
\ref{q6:sec:obstruction}.

\subsection*{Reconstruction structure and proof ideas}
The quadratic procedure rests on a constraint special to heat evolution.
The record first gives \(b_2=c_1(P)\). Removing the corresponding observed
time translation, set
\[
 \sigma=\frac{b_2}{M},\qquad
 Q=e^{-\sigma\partial_z^2/2}P
   =z^N+\sum_{j=3}^Nw_jz^{N-j};
 \qquad D_P(t)=D_Q(t+\sigma).
\]
We call \(Q\) the \emph{heat-slice representative}. For \(3\le j\le N\),
Theorem~\ref{tri:thm:triangle} gives
\begin{equation}\label{eq:intro-triangular}
 c_j(Q)=\gamma_{N,j}w_j^2+L_j(w_3,\ldots,w_{j-1})w_j
        +H_j(w_3,\ldots,w_{j-1}),
 \qquad \gamma_{N,j}\ne0,
\end{equation}
where \(L_j,H_j\) are polynomials in the preceding slice coordinates.
Once those coordinates are chosen, the next equation gives at most two
possibilities for \(w_j\); the remaining record coefficients test the
candidates. The selected-coefficient map is proper: bounded selected
record coefficients bound the slice coordinates successively. Since the
record also fixes \(b_2\), the full source candidates remain bounded.
The exact coefficient and support restrictions are proved in Section~\ref{sec:triangular}.

The structural input is finite dual Hermite orthogonality
\cite{deBoorSaff1986,AHV2021}, specialized in Lemma~\ref{tri:lem:reverse}
to evaluations at the critical points of a Hermite heat polynomial.
We apply this identity to the all-orders heat-discriminant expansion to
prove \eqref{eq:intro-triangular}. Properness and an explicit regular record with
exactly two preimages then identify the generic degree, the half-turn
providing the matching lower bound. Appendix~\ref{app:calibration}
constructs that record.

The rank proof has a different mechanism. A source variation invisible to
all record coefficients has a heat evolution vanishing at each simple
collision. Its resultant with \((F_P)_z\) therefore vanishes at every
simple collision time. Outside the even fixed locus, meaning even-degree
sources fixed by \(\iota\), the common-factor analysis makes that
resultant nonzero. Its parabolic degree bounds the number of such times;
the fixed-locus symmetry count completes the threshold. These inputs are
proved in Appendix~\ref{app:local-rank}.

The sharp estimates require control of cancellation between two varying
sources. Standard semialgebraic tools
\cite{BCR,LeePham2022,BasuMohammadNezhad2024} reduce the estimates to
vanishing-order comparisons along pairs of one-parameter families.
In degree five, a direct algebraic argument first separates the half-turn
orbits, and the arc analysis proves the local inverse bound at the origin.
Positive weighted dilation extends that bound to bounded sets. Explicit pairs prove sharpness or give the
higher-degree obstructions; the general arc criterion does not itself
supply the sharp exponents.

\subsection*{Relation to other inverse problems}
A close algebraic comparison is recovery of plane curves from their branch
points under projection \cite{AgostiniEtAl2024}. There one recovers a plane
curve, modulo projective transformations preserving the projection, from a
discriminant describing its branch points. Here the family is constrained
by \((F_P)_t=(F_P)_{zz}/2\), and the spatial and leading-coefficient
normalizations are fixed. Finiteness of a general discriminant fiber does
not identify its cardinality: in the heat family we prove that a generic
record has one half-turn orbit, and separately control differential rank at
certain multiple records.

Time encoding on shift-invariant signal spaces
\cite{GontierVetterli2014} also uses event times as reconstruction data,
but its sampling-density hypotheses and signal class are different from
this fixed-degree, complete complex collision record. Classical
root-perturbation estimates \cite{Beauzamy1999} provide local comparisons
between simple time roots and record coefficients; proper holomorphic
mapping theory \cite{Gunning1990} provides the finite-map framework.
The heat-specific hierarchy, repeated-record rank criterion, and sharp
low-degree inverse estimates are the results established here using those
inputs.

\subsection*{Rational Burgers interpretation and global field estimates}
The Cole--Hopf logarithmic derivative
\[
 u_P(z,t)=-\frac{(F_P)_z(z,t)}{F_P(z,t)}
\]
satisfies
\((u_P)_t+u_P(u_P)_z=\tfrac12(u_P)_{zz}\) away from its poles.
This realization and rational pole dynamics are classical
\cite{DeconinckKimuraSegur2007,Senouf1997}; complex heat zeros and Burgers
singularities are studied in \cite{PolacikSverak2008}.
In this normalized rational class, collisions of polynomial zeros are
collisions of complex poles. With the discriminant multiplicities defined
above, their weighted time record is exactly \(\mathcal T(P)\).
Section~\ref{sec:poles} gives the full residue and temporal-weight formulas
and transfers local inverse estimates to compact pole-free spacetime sets.
This is the same inverse observation in solution-field coordinates.

A separate estimate controls complete real forward trajectories. For even
\(N\ge4\) and every nonempty compact family
\(K\subset\{P\in\R[z]\cap\mathcal P_N:P(x)>0\text{ for every }x\in\R\}\),
we prove
\[
 \|P-Q\|_\infty\asymp_K
 \sup_{x\in\R,\,t\ge0}(1+x^2+t)^{3/2}
 |u_P(x,t)-u_Q(x,t)|,\qquad P,Q\in K.
\]
The positivity assumption keeps the real forward flow smooth, and solution
differences have sharp \(t^{-3/2}\) decay. This is a global
coefficient--trajectory comparison; recovery from collision times still
uses a full-rank local inverse branch. The data are complex pole-collision
times, not a list of real forward blow-up times. Neither general Burgers
initial data nor real-only or incomplete collision records are covered.

\subsection*{Organization}
Sections~\ref{sec:setup}--\ref{sec:stability} develop the two record metrics,
exact reconstruction, generic and repeated-record regularity, and inverse
moduli. Remark~\ref{prop:root-transfer} records the transfer to source zeros;
Section~\ref{sec:poles} treats rational Burgers flows.
Appendix~\ref{app:local-rank} contains the rank inputs, and
Appendix~\ref{app:calibration} constructs the explicit fibers used to
determine the generic degree.

\section{Polynomial heat flow and two record metrics}\label{sec:setup}

Away from collisions, the zeros satisfy
\begin{equation}\label{eq:intro-cm}
 \dot z_j=\sum_{k\ne j}\frac1{z_k-z_j},
 \qquad j=1,\ldots,N.
\end{equation}
The classical polynomial encoding identifies this dynamics with heat-evolving
monic root polynomials; coefficient evolution continues through collisions
\cite{Calogero1978,Sokal2023,JYH2026}.  We use the dynamics only to interpret
the inverse observation.

Throughout, $N\ge2$ unless a stronger restriction is stated. We use
$\mathcal P_N$, $F_P$, $D_P$, $M$ and $\mathcal C_N$ as defined in the
Introduction.  For later use, write
\[
 K_m(z,t):=e^{t\partial_z^2/2}z^m,
 \qquad K_m(z):=K_m(z,1).
\]
Denote the member with coefficient vector
$\mathbf b=(b_2,\ldots,b_N)$ by $P_{\mathbf b}$, and write
$F_{\mathbf b}=F_{P_{\mathbf b}}$, $D_{\mathbf b}=D_{P_{\mathbf b}}$.
With the discriminant convention in \eqref{eq:intro-record}, the time record
has degree $M=\binom N2$ and fixed leading coefficient
\[
 \kappa_N=(-1)^M\prod_{m=1}^Nm^m;
\]
see \cite{Sokal2023} and Appendix~\ref{loc:app:parabolic}.

The half-turn \(\iota\) in \eqref{eq:intro-halfturn} acts on coefficients by
\begin{equation}\label{eq:halfturn-coefficients}
 (\iota\mathbf b)_j=(-1)^jb_j.
\end{equation}
The heat operator commutes with $\iota$, and $\mathcal C_N\circ\iota=\mathcal C_N$.
The coefficient and quotient distances are
\begin{equation}\label{eq:orbit-distance}
 \|P_{\mathbf b}-P_{\widetilde{\mathbf b}}\|_\infty
 =\max_{2\le j\le N}|b_j-\widetilde b_j|,
 \qquad
 d_\iota(P,Q)=\min\{\|P-Q\|_\infty,\|P-\iota Q\|_\infty\}.
\end{equation}

The bottleneck distance on the complete time multisets is
\begin{equation}\label{eq:time-bottleneck}
 d_{\mathrm{time}}(P,Q)
 =\min_{\pi\in S_M}\max_{1\le i\le M}
   |\tau_i(P)-\tau_{\pi(i)}(Q)|.
\end{equation}
This is a metric on monic record polynomials, but only a pseudometric on
sources or half-turn orbits until separation is known on the source set in
question.  We always use all \(M\) complex times with their multiplicities;
no real-only, forward-time, missing-event, or unknown-multiplicity statement
is implicit.

Two equivariances will be used repeatedly.  For \(\lambda\in\C^\times\),
define \(S_\lambda P_{\mathbf b}:=P_{S_\lambda\mathbf b}\) by
\((S_\lambda\mathbf b)_j=\lambda^jb_j\).  Then
\begin{equation}\label{eq:parabolic-equivariance}
 F_{S_\lambda P}(z,t)=\lambda^N F_P(z/\lambda,t/\lambda^2),
 \qquad
 c_r(S_\lambda P)=\lambda^{2r}c_r(P).
\end{equation}
Heat translation gives
\begin{equation}\label{eq:heat-translation}
 D_{e^{\sigma\partial_z^2/2}P}(t)=D_P(t+\sigma).
\end{equation}
In particular the first normalized coefficient is
\begin{equation}\label{eq:c1}
 c_1(P)=b_2.
\end{equation}
Set
\begin{equation}\label{tri:eq:slice}
 \sigma=\frac{b_2}{M},
 \qquad
 Q=e^{-\sigma\partial_z^2/2}P
   =z^N+\sum_{j=3}^Nw_jz^{N-j}.
\end{equation}
Then $D_P(t)=D_Q(t+\sigma)$. For
\(N\ge3\), one has \(c_1(Q)=c_2(Q)=0\); the second vanishing follows from
Theorem~\ref{tri:thm:triangle}.  For \(N=2\), only \(c_1(Q)=0\) is present.
On this heat slice we write \(c_r(w)=c_r(Q)\) and use the weights
\(
 \operatorname{wt}(w_j)=j
\),
\(
 \operatorname{wt}(c_r)=2r.
\)

\begin{example}[The cubic record and its two candidates]\label{ex:cubic}
Continuing the cubic calculation in the Introduction,
\[
 \frac{D_P(t)}{-108}
 =t^3+b_2t^2+\frac{b_2^2}{3}t+\frac{b_2^3}{27}+\frac{b_3^2}{4}.
\]
The translated record $s^3+b_3^2/4$ determines one half-turn orbit,
with the two candidates coinciding at $b_3=0$; the relation
$c_2=c_1^2/3$ also tests compatibility.

This calculation already shows the difference between uniqueness modulo
symmetry and regularity. On bounded coefficient sets, differences of $b_2$
and $b_3^2$ are bounded by a constant times the record difference. Since
\[
 \min\{|b_3-\widetilde b_3|,|b_3+\widetilde b_3|\}^2
 \le |b_3^2-\widetilde b_3^{\,2}|,
\]
the quotient inverse has a uniform exponent $1/2$. The pair
$z^3+b_2z+u$ and $z^3+b_2z$ has source distance $|u|$ and normalized
record difference $|u|^2/4$, so this exponent is sharp near $b_3=0$.

For the collision-time metric, the same cubic inverse is Lipschitz on every
bounded coefficient set.  Indeed, the three time roots have mean
$\mu=-b_2/3$.  Under an optimal matching, the two means differ by at most
$e=d_{\mathrm{time}}(P,Q)$.  After subtracting the respective means, matched
roots $\xi,\widetilde\xi$ satisfy
$|\xi-\widetilde\xi|\le2e$ and
$\xi^3=-b_3^2/4$, $\widetilde\xi^{\,3}=-\widetilde b_3^{\,2}/4$.
If $R_*=\max\{|\xi|,|\widetilde\xi|\}$, factorization of
$b_3^2-\widetilde b_3^{\,2}$ gives
\[
 \min\{|b_3-\widetilde b_3|,|b_3+\widetilde b_3|\}
 \le12R_*^{1/2}e,
 \qquad |b_2-\widetilde b_2|\le3e.
\]
The constant is uniform on bounded source sets.  Heat translation shows that
the optimal uniform timing power on every full neighborhood of a Hermite
cubic is $1$.
\end{example}

We use the following coefficient/root comparisons in the present
normalization; see also \cite{Beauzamy1999}.

\begin{proposition}[Comparison of coefficient and collision-time metrics]
\label{metric:prop:comparison}
Let
\(
 p(t)=t^M+c_1t^{M-1}+\cdots+c_M
\)
and
\(
 \widetilde p(t)=t^M+\widetilde c_1t^{M-1}+\cdots+\widetilde c_M
\)
be monic.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If all roots of both polynomials have modulus at most $R$, then, for
$1\le j\le M$,
\[
 |c_j-\widetilde c_j|
 \le j\binom Mj\max\{1,R\}^{j-1}d_B(p,\widetilde p),
\]
where $d_B$ is the bottleneck distance between their root multisets.
Consequently, on every bounded source set $K\subset\mathcal P_N$ there is
$L_K<\infty$ such that
\[
 \|\mathcal C_N(P)-\mathcal C_N(Q)\|_\infty
 \le L_K d_{\mathrm{time}}(P,Q),\qquad P,Q\in K.
\]
\item On every compact family of squarefree monic degree-$M$ records,
coefficient maximum norm and root bottleneck distance are bi-Lipschitz
equivalent.
\end{enumerate}
\end{proposition}
\begin{proof}
Under an optimal matching, telescope the $\binom Mj$ products in Vieta's
formula. Each changes by at most $j\max\{1,R\}^{j-1}d_B$, proving
\textup{(i)}; bounded sources have bounded record coefficients and roots.
For \textup{(ii)}, local simple-root labels satisfy
$\partial\tau_i/\partial c_j=-\tau_i^{M-j}/p'(\tau_i)$.
Uniform root separation and compactness bound these derivatives on a finite
cover by smaller convex coefficient balls, giving a uniform matching bound
for sufficiently close pairs.  For the remaining pairs, bounded root diameter
and a positive lower bound for coefficient distance give the same conclusion.
Combine with \textup{(i)}; no global labels are needed.  See also
\cite{Beauzamy1999}.
\end{proof}

\begin{remark}[Transfer to source zeros]\label{prop:root-transfer}
Let $z_1(P),\ldots,z_N(P)$ denote the roots of $P$, counted with multiplicity.
For $P,Q\in\mathcal P_N$, define
\[
 \begin{aligned}
 d_{\rm root}(P,Q)&=\min_{\pi\in S_N}\max_j|z_j(P)-z_{\pi(j)}(Q)|,\\
 d_{{\rm root},\iota}(P,Q)
 &=\min\{d_{\rm root}(P,Q),d_{\rm root}(P,\iota Q)\}.
 \end{aligned}
\]
On a compact $\iota$-invariant simple-root source set $K$, applying
Proposition~\ref{metric:prop:comparison}(ii) with degree $N$ in place of $M$
and taking the minimum over $Q,\iota Q$ gives
$d_{{\rm root},\iota}(P,Q)\le A_Kd_\iota(P,Q)$ for some $A_K<\infty$.
Every coefficient-source inverse estimate on $K$ therefore transfers to
unordered source zeros with the same exponent.
\end{remark}


\section{An all-degree quadratic reconstruction hierarchy}\label{sec:triangular}
Passing to the heat slice removes the translation direction, but it does not
make the discriminant coefficients visibly triangular: a priori, each one is a
coupled weighted polynomial in all source coordinates.  The key mechanism is
the finite trace identity of Lemma~\ref{tri:lem:reverse} over the critical
nodes of the Hermite heat polynomial.  It shows that \(c_r\) contains no slice
variable \(w_j\) with \(j>r\) and, for \(3\le r\le N\), isolates a nonzero
quadratic coefficient of \(w_r^2\).  We first state the resulting all-degree
hierarchy and then derive it from that identity.

We use the falling-factorial convention
\[
 (a)_m=a(a-1)\cdots(a-m+1),\qquad (a)_0=1.
\]
If \(a\in\mathbb Z_{\ge0}\) and \(m>a\), then \((a)_m=0\).  For a monomial
\(w^\alpha\) and a polynomial or formal power series \(f\), \([w^\alpha]f\)
denotes the coefficient of \(w^\alpha\) in \(f\).  Finally set
\begin{equation}\label{tri:eq:gamma}
 \gamma_{N,j}=\frac{(-1)^{j+1}j}{2(N)_j},
 \qquad 3\le j\le N.
\end{equation}

For $3\le j\le N$, write
$w_{<j}:=(w_3,\ldots,w_{j-1})$, with $w_{<3}$ the empty tuple.

\begin{theorem}[Triangular collision coefficients]\label{tri:thm:triangle}
For every $N\ge3$ the following hold.
\begin{enumerate}
\item If $w^\alpha$ has nonzero coefficient in some $c_r(w)$, then
\begin{equation}\label{tri:eq:balance}
 2j\le\sum_{k=3}^N k\alpha_k=2r
       \quad\hbox{for every }j\hbox{ with }\alpha_j>0.
\end{equation}
\item Moreover $c_1=c_2=0$, and, for $r\ge3$,
$c_r(w)\in\C[w_3,\ldots,w_{\min(r,N)}]$.
For $3\le j\le N$ there are weighted-homogeneous polynomials $L_j,H_j$
in $w_3,\ldots,w_{j-1}$ such that
\begin{equation}\label{tri:eq:triangle}
 c_j(w)=\gamma_{N,j}w_j^2+L_j(w_{<j})w_j+H_j(w_{<j}).
\end{equation}
Here $\wt(L_j)=j$, $\wt(H_j)=2j$, and $\gamma_{N,j}\ne0$.
The polynomial $L_jw_j+H_j$ has no monomial of ordinary degree less than three.
\item Before the heat-time change, $c_1(P_{\mathbf b})=b_2$.
For every $2\le r\le M$, $c_r(P_{\mathbf b})$ depends only on
$b_2,\ldots,b_{\min(r,N)}$.
\end{enumerate}
\end{theorem}
The all-orders assertion \eqref{tri:eq:balance} and the diagonal coefficient
\eqref{tri:eq:gamma} are proved below from the critical-node orthogonality.

\subsection{Reversed Hermite polynomials and all-orders vanishing}
Put $n=N-1$. Throughout this subsection, write $K_m(x):=K_m(x,1)$.
Define polynomials in one variable by
\begin{equation}\label{tri:eq:reverse}
 R_0(x)=1,\quad R_1(x)=x,\quad
 R_{\ell+1}(x)=xR_\ell(x)+(n-\ell)R_{\ell-1}(x)\quad(\ell\ge1).
\end{equation}
For a polynomial $f$ write
$\Tr_n(f)=\sum_{K_n(\zeta)=0} f(\zeta)$; all roots in this sum are simple.

\begin{lemma}[Uniform critical-node orthogonality]\label{tri:lem:reverse}
\begin{enumerate}[label=\textup{(\roman*)}]
\item One has $R_n=K_n$. Every $R_\ell$ with $\ell\ge n$ vanishes at every
root of $K_n$.
\item For $0\le\ell,m<n$,
\begin{equation}\label{tri:eq:orth}
 \Tr_n(R_\ell R_m)
 =n(-1)^\ell(n-1)_\ell\,\delta_{\ell m}.
\end{equation}
Thus $\Tr_n(R_\ell A)=0$ whenever $\deg A<\ell<n$.
\item For $p=K_N$, $q_j=K_{N-j}$, $3\le j\le N$, and
$A_j=(-1)^j/(n)_{j-1}$, evaluation at a root $\zeta$ of $K_n$ gives
\begin{align}\label{tri:eq:jet-ratios}
 \frac{q_j^{(k)}(\zeta)}{p(\zeta)}
  &=(-1)^k A_jR_{j+k-2}(\zeta) \quad(k\ge0),\\
 \frac{p^{(k)}(\zeta)}{p(\zeta)}
  &=N(-1)^kR_{k-2}(\zeta) \quad(k\ge2).\notag
\end{align}
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\widehat Q_\ell^{(n)}$ be the monic dual Hermite polynomials for
physicists' Hermite zeros, normalized by $\widehat Q_0^{(n)}=1$,
$\widehat Q_1^{(n)}=x$, with recurrence
$\widehat Q_{\ell+1}^{(n)}=x\widehat Q_\ell^{(n)}-(n-\ell)\widehat Q_{\ell-1}^{(n)}/2$.
Finite duality gives equal weights $1/n$ and squared monic norms
$(n-1)_\ell/2^\ell$; see \cite[Proposition~2.4 and Section~4]{AHV2021}
and \cite{deBoorSaff1986}.
The change
$R_\ell(x)=(\ii\sqrt2)^\ell\widehat Q_\ell^{(n)}(x/(\ii\sqrt2))$
gives \eqref{tri:eq:reverse} and \eqref{tri:eq:orth}.
Duality also gives $R_n=K_n$; since $R_{n+1}=xR_n$, the recurrence
makes every later $R_\ell$ divisible by $R_n$.

At a critical node, $K_{N-1}=0$ and
$K_N=(N-1)K_{N-2}$. Downward use of the Hermite recurrence gives
$K_{N-j}/K_N=A_jR_{j-2}$.
Now $K_m^{(k)}=(m)_kK_{m-k}$. The falling factorials cancel to give
\eqref{tri:eq:jet-ratios} as long as $k\le N-j$. For larger $k$, the left side
is zero and the index on the right is at least $n$, so the right side is
zero as well. The formula for $p^{(k)}$ follows in the same way.
The denominator $p(\zeta)$ is nonzero because $K_N$ and $K_{N-1}$ have no
common root, by their recurrence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tri:thm:triangle}]
Set
\[
 H_w(x)=p(x)+\sum_{j=3}^Nw_jq_j(x),\qquad
 \Gamma_N(w)=\Disc(H_w)/\kappa_N.
\]
This is a polynomial with constant term $1$. At each critical node
$\zeta$ of $p$, let $\zeta+\delta_\zeta(w)$ be the nearby critical point of
$H_w$. The implicit function theorem applies because
$p''(\zeta)=Np(\zeta)\ne0$.
The coefficients of $\delta_\zeta$ are represented by the same formal
polynomials in the node variable $\zeta$; we retain the subscript to record
that the resulting series is evaluated separately at each node.
For a multiindex $\alpha$, put $s(\alpha)=\sum j\alpha_j$.

\smallskip\noindent\emph{Critical-point coefficients.}\par
The critical-point equation, divided by $p(\zeta)$, begins with $N\delta_\zeta$.
By \eqref{tri:eq:jet-ratios} its other coefficients are polynomials in
$\zeta$. Recursive coefficient comparison proves that
\begin{equation}\label{tri:eq:degree-delta}
 [w^\alpha]\delta_\zeta(w)=d_\alpha(\zeta),\qquad
       \deg d_\alpha\le s(\alpha)-1 \quad(\alpha\ne0).
\end{equation}
Indeed a term of the unperturbed critical-point equation containing
$\delta_\zeta^k$, $k\ge2$, has a polynomial coefficient of degree at most
$k-1$. A term with $w_j\delta_\zeta^k$ has a coefficient of degree at most
$j+k-1$. Substituting the inductive bounds gives degree at most
$s(\alpha)-1$ in either case. Only division by the nonzero constant $N$
is needed to determine the next coefficient.

\smallskip\noindent\emph{Critical values and the balance rule.}\par
Let $W_\zeta(w)=H_w(\zeta+\delta_\zeta(w))/p(\zeta)$. The unperturbed
value has no linear term in $\delta_\zeta$, and \eqref{tri:eq:jet-ratios} gives
\begin{equation}\label{tri:eq:degree-W}
 [w^\alpha](W_\zeta-1),\ [w^\alpha](W_\zeta^{-1}-1)
 \quad\hbox{polynomial in }\zeta\hbox{ of degree at most }
 s(\alpha)-2 \quad(\alpha\ne0).
\end{equation}
For the first bound, a term in $\delta_\zeta^k$, $k\ge2$, has degree at most
$k-2$, and a term $w_j\delta_\zeta^k$ has degree at most $j+k-2$.
For the reciprocal, expand $(1+(W_\zeta-1))^{-1}$; a product of $r\ge1$
nonconstant coefficients has degree at most $s(\alpha)-2r$.
These degree bounds do not assume a truncation in the number of parameters.

The critical-value product formula for a monic polynomial gives
\begin{equation}\label{tri:eq:logderivative}
 \partial_{w_j}\log\Gamma_N(w)
 =\sum_{K_n(\zeta)=0}\frac{q_j(\zeta+\delta_\zeta(w))}
                              {p(\zeta)W_\zeta(w)}.
\end{equation}
Fix a monomial in the variables on the right with total index sum $s<j$.
For the $k=0$ Taylor term of $q_j$, a nonconstant coefficient of
$W_\zeta^{-1}$
has degree at most $s-2<j-2$. Its product with $R_{j-2}$ has zero trace
by Lemma~\ref{tri:lem:reverse}. If $s=0$, the same conclusion follows from
$\Tr_n(R_{j-2})=0$.
For a $k\ge1$ Taylor term, the coefficient of
$\delta_\zeta^k/W_\zeta$ has degree at
most $s-k$. It multiplies $R_{j+k-2}$. If $j+k-2\ge n$, this latter
polynomial vanishes at the nodes. Otherwise
$s-k<j+k-2$, and orthogonality again kills the trace.

Thus a monomial of $\log\Gamma_N$ cannot have one index larger than the
sum of all its other indices. Products of monomials with this property
again have the property. Exponentiating the formal logarithm therefore
proves the same restriction for $\Gamma_N$.
Equivalently, setting $t=\tau^{-2}$ gives
\[
 \frac{\tau^{2M}}{\kappa_N}D_Q(\tau^{-2})
 =\Gamma_N(\tau^3w_3,\ldots,\tau^Nw_N).
\]
Hence the coefficient of $\tau^{2r}$ is exactly $c_r(w)$. This proves
\eqref{tri:eq:balance} and locality.

\smallskip\noindent\emph{The quadratic diagonal.}\par
Differentiate \eqref{tri:eq:logderivative} once more at $w=0$.
The critical-point equation gives
$\partial_{w_k}\delta_\zeta(0)=-q_k'(\zeta)/p''(\zeta)$,
while $p''(\zeta)=Np(\zeta)$. Thus
\[
 \partial_{w_k}\partial_{w_j}\log\Gamma_N(0)
 =-\sum_{K_n(\zeta)=0}
 \left(\frac{q_j(\zeta)q_k(\zeta)}{p(\zeta)^2}
 +\frac{q_j'(\zeta)q_k'(\zeta)}{Np(\zeta)^2}\right).
\]
Since the first derivatives vanish, $\Gamma_N$ and $\log\Gamma_N$ have
the same Hessian at zero. Substituting \eqref{tri:eq:jet-ratios} and
\eqref{tri:eq:orth} makes every mixed coefficient zero; the coefficient of
$w_j^2$ is
\begin{align*}
 -\frac{A_j^2}{2}\left
 \{n(-1)^{j-2}(n-1)_{j-2}
   +\frac nN(-1)^{j-1}(n-1)_{j-1}\right\}
 &=\frac{(-1)^{j+1}j}{2N(n)_{j-1}}\\
 &=\frac{(-1)^{j+1}j}{2(N)_j}=\gamma_{N,j}.
\end{align*}
For $j=N$, the second trace vanishes and the same formula follows because
$(n-1)_n=0$. The ordinary linear part is zero by
\eqref{tri:eq:logderivative} at zero.
Weight $2j$ and locality now give \eqref{tri:eq:triangle} and the asserted
orders of its remainder.

\smallskip\noindent\emph{Return to the original coordinates.}\par
Finally, the change \eqref{tri:eq:slice} is triangular
in the source index. Translation of the record makes its $r$th coefficient
a polynomial in $\sigma$ and the slice coefficients of index at most $r$.
This proves the last assertion.
\end{proof}

\subsection{Triangular maps and exact candidate generation}
Assume $N\ge3$ and normalize
\[
 g_j=\frac{c_j}{\gamma_{N,j}}
     =w_j^2+\ell_j(w_{<j})w_j+r_j(w_{<j}),\qquad
 \ell_j=\frac{L_j}{\gamma_{N,j}},\quad
 r_j=\frac{H_j}{\gamma_{N,j}},\quad 3\le j\le N.
\]
Put $\Phi_N=(g_3,\ldots,g_N)$. These are selected \emph{coefficients}
of the full record, not individual collision times. The slice half-turn is
$(\iota w)_j=(-1)^jw_j$.

\begin{theorem}[Proper quadratic reconstruction map]\label{tri:thm:free}
The map
\[
 \Phi_N:\C^{N-2}\longrightarrow\C^{N-2}
\]
is onto, proper, and finite-to-one.  Its holomorphic mapping degree is
$2^{N-2}$: for every target $Y$, the sum of the local holomorphic
multiplicities over $\Phi_N^{-1}(Y)$ is $2^{N-2}$.  Consequently every
fiber contains at most $2^{N-2}$ distinct points and at most $2^{N-3}$
distinct half-turn orbits.  The same bounds hold for a full collision record,
whose fiber is obtained by testing the selected candidates against the
remaining record coefficients.
\end{theorem}
\begin{proof}
Successive solution of the monic quadratics gives surjectivity and at most
$2^{N-2}$ points in a fiber. Bounded targets bound the coordinates successively, proving properness.
For a fixed target $Y$, successive division by the monic quadratic
relations shows that
$\C[w_3,\ldots,w_N]/(g_3-Y_3,\ldots,g_N-Y_N)$ has basis
$w_3^{e_3}\cdots w_N^{e_N}$, $e_j\in\{0,1\}$.
Each successive monic quadratic gives a free module of rank two over the
preceding quotient, also when that quotient has nilpotents.
Thus the dimension is $2^{N-2}$, the sum of the local holomorphic
multiplicities \cite[Chapter~3]{Gunning1990}.

The first equation is $w_3^2=Y_3$.  If $Y_3\ne0$, choose one square
root: each half-turn orbit has exactly one representative with that
$w_3$ value, and the remaining $N-3$ quadratics give at most $2^{N-3}$
representatives.  If $Y_3=0$, those quadratics give at most $2^{N-3}$
points in total.  Testing the remaining coefficients only removes
candidates, so the same bounds hold for a full record.
\end{proof}

\begin{remark}[Critical set of the selected map]\label{tri:cor:ramification}
Completing the squares gives a triangular polynomial automorphism
$\xi_j=w_j+\ell_j(w_{<j})/2$, commuting with $\iota$, and
\[
 \det\frac{\partial(c_3,\ldots,c_N)}{\partial(w_3,\ldots,w_N)}
 =\left(\prod_{j=3}^N2\gamma_{N,j}\right)\prod_{j=3}^N\xi_j.
\]
Indeed the Jacobian is triangular, and weighted homogeneity gives
$\ell_j(\iota w)=(-1)^j\ell_j(w)$. Thus the selected critical hypersurfaces
meet transversely, with first-order vanishing on a single component.
This does not identify the critical-value set or the full-record critical set.
\end{remark}

\paragraph{Exact candidate reconstruction.}
For any proposed normalized full record, recover $b_2=c_1$, undo the known
time translation, and check $c_1(Q)=c_2(Q)=0$ on the heat slice.
Let $Y_j$ be the translated target value of $g_j=c_j/\gamma_{N,j}$.
Solve $g_j=Y_j$ successively for $j=3,\ldots,N$, retaining every root, and
test the candidates against $c_{N+1},\ldots,c_M$ when present.
The survivors form exactly the full fiber, with the source, orbit and
selected-system multiplicity bounds of Theorem~\ref{tri:thm:free}; an empty
set means incompatibility. No genericity or simple-root assumption is needed.
For exact algebraic data only arithmetic, square roots and exact equality
tests are required; no efficient or numerically stable implementation is claimed.

Every preimage solves the successive equations, and a survivor matches all
coefficients of the monic record. Monic quadratic solution covers all
degeneracies without division by variable data.


\section{Generic recovery and regularity beyond squarefree records}\label{sec:generic}

We combine the finite candidates of Section~\ref{sec:triangular} with a
regular fiber containing exactly two sources.  Unless qualified as Zariski,
topology in this section means the usual complex-analytic topology on the
record image.

The observation $\mathcal C_N$ is proper: bounded records bound $b_2=c_1$
and, after the known heat translation, all selected $g_j$.
Theorem~\ref{tri:thm:free} then bounds $w$, and the polynomial source
change bounds $P$. Thus compact records have compact preimages. Put
\[
 \mathcal Y_N=\mathcal C_N(\mathcal P_N).
\]
Proper mapping theory makes $\mathcal Y_N$ closed, irreducible, and of
dimension $N-1$, with $\mathcal C_N$ finite-to-one over it. We use the
standard covering and mapping facts in
\cite[Chapters~3, 12, and 14]{Gunning1990}.

\begin{theorem}[Generic exact recovery]\label{thm:generic-recovery}
For every \(N\ge3\), there is an open dense subset
\(\mathcal U_N\) of the regular part of \(\mathcal Y_N\) such that, for every
\(y\in\mathcal U_N\),
\[
 \mathcal C_N^{-1}(y)=\{P,\iota P\}
\]
for some \(P\in\mathcal P_N\setminus\operatorname{Fix}(\iota)\), and
\(D\mathcal C_N\) has rank \(N-1\) at both points.  Since the observation is
polynomial, the exceptional set is contained in a proper algebraic subset of
$\mathcal Y_N$; hence the same conclusion holds on a nonempty Zariski-open
subset of the record image.
\end{theorem}

The theorem concerns the complete time-only record.  It does not assume that
the initial roots are real, and it does not use collision locations or
particle labels.

\begin{theorem}[Sources with squarefree records are locally nondegenerate]
\label{thm:squarefree-rank}
If \(D_P\) is squarefree, then the source \(P\) is full rank:
\[
 \operatorname{rank}D\mathcal C_N(P)=N-1.
\]
After locally labeling the \(M=\binom N2\) collision times, the map from the
initial coefficients to the ordered collision times has the same rank.
\end{theorem}

Consequently, one may select \(N-1\) locally labeled collision times that
form local holomorphic coordinates on \(\mathcal P_N\) near \(P\).

The repeated-record theorem below contains the squarefree case;
local simple-root coordinates identify the two ranks.

\begin{proof}
For $N\ge3$, apply Theorem~\ref{rank:thm:persistence} with
$\mathfrak r(P)=0$. Its proof below uses only Appendix~\ref{app:local-rank},
not calibration or generic recovery. For $N=2$, use $c_1=b_2$.  The Jacobian from ordered simple roots
to coefficients is a nonzero Vandermonde determinant, so locally labeled
times have the same rank.  The inverse-function theorem applied to any
$N-1$ independent components gives the asserted coordinates.
\end{proof}

The following regular calibration fiber determines the generic degree.

\begin{proposition}[A regular record with exactly two sources]\label{prop:calibration}
For every \(N\ge3\), there exists \(P_*\notin\operatorname{Fix}(\iota)\)
such that
\[
 \mathcal C_N^{-1}(\mathcal C_N(P_*))=\{P_*,\iota P_*\}
\]
and \(D\mathcal C_N\) has rank \(N-1\) at both points.
For odd \(N\), one may take \(P_*(z)=z^N+\eta\) with \(\eta\ne0\).
For even \(N\), one may take \(P_*(z)=z^N+cz+\eta\) for suitable
\(c\eta\ne0\).
\end{proposition}

The proof of this calibration proposition is placed
in Appendix~\ref{app:calibration}.  The fiber computation uses the
triangular hierarchy
\eqref{tri:eq:triangle}.  In both parities the chosen record is squarefree,
so Theorem~\ref{thm:squarefree-rank} gives regularity. Odd-degree squarefreeness
follows from the distinct Hermite critical values; in even degree an odd
perturbation separates the paired collision times.

\begin{proof}[Proof of Theorem~\ref{thm:generic-recovery}]
The successive monic equations make the source coordinate ring finite over
the ring generated by $b_2=c_1$ and the heat-translated selected coefficients,
hence also over the full-record ring.
Thus $\mathcal C_N$ is finite onto the irreducible affine variety $\mathcal Y_N$.
Delete its singular locus, the critical-value image, and the fixed-locus image.
These are proper closed algebraic sets: calibration gives full rank somewhere,
$\dim\operatorname{Fix}(\iota)=\lfloor N/2\rfloor<N-1$, and finite maps
preserve dimension.
Their complement $\mathcal U_N$ is connected and supports an unramified
covering of constant degree $e$ \cite[Chapters~3, 12, and 14]{Gunning1990}.
Choose disjoint neighborhoods of the two regular calibration sources where
$\mathcal C_N$ is injective. Properness excludes other preimages over a
sufficiently small neighborhood of their common record, so $e\le2$.
Every fiber over $\mathcal U_N$ is a nonempty union of free half-turn pairs;
hence $e\ge2$. Thus $e=2$, as asserted.
\end{proof}

\subsection{Repeated records and local timing inversion}

Repeated collision times do not by themselves force loss of rank.  Define the
total repeated-time mass
\begin{equation}\label{rank:def:repeated-mass}
 \mathfrak r(P)
 =\sum_{T:\,D_P(T)=D'_P(T)=0}\ord_{t=T}D_P(t)
 =M-\#\{T:D_P(T)=0,\ D'_P(T)\ne0\}.
\end{equation}
Thus a repeated time of multiplicity $k$ contributes $k$, rather than $k-1$.

\begin{theorem}[Rank persistence through repeated records]
\label{rank:thm:persistence}
Put
\[
 h_3=3,\qquad h_4=4,\qquad
 h_N=\left\lceil\frac{3(N-1)}2\right\rceil\quad(N\ge5).
\]
For every centered monic polynomial of degree $N\ge3$,
\[
 \mathfrak r(P)<h_N
 \quad\Longrightarrow\quad
 \operatorname{rank}D\mathcal C_N(P)=N-1.
\]
More precisely, if $P\notin\operatorname{Fix}(\iota)$, or if $N$ is odd,
and
\(0\ne Q_0\in\ker D\mathcal C_N(P)\subset
T_P\mathcal P_N\simeq\C[z]_{\le N-2}\) is a source perturbation of degree
\(q=\deg Q_0\), then
\begin{equation}\label{rank:eq:degree-sensitive}
 \mathfrak r(P)
 \ge M-\left\lfloor\frac{q(N-1)}2\right\rfloor.
\end{equation}
If $b_3\ne0$, rank loss requires
$\mathfrak r(P)\ge2(N-1)$ for $N\ge4$; for $N=3$, $b_3\ne0$ already implies
full rank.
\end{theorem}
\begin{proof}
For a nonzero kernel direction $Q_0$ of degree $q$, put
$Q=e^{t\partial_z^2/2}Q_0$ and $\mathcal R(t)=\Res_z((F_P)_z,Q)$.
Outside the even fixed locus, Lemmas~\ref{rank:lem:reflection} and
\ref{loc:lem:resbound} give $\mathcal R\not\equiv0$ and
$\deg_t\mathcal R\le\lfloor q(N-1)/2\rfloor$.
At a simple time $T$, Proposition~\ref{loc:prop:anytime-multiplicity}
gives a unique exact double root $a_T$. Its continuation from
Proposition~\ref{loc:prop:simple-stability} satisfies
$D'_P(T)T'(0)=0$, because the record-coefficient variation vanishes.
Thus $T'(0)=0$, and \eqref{loc:eq:time-variation} gives $Q(a_T,T)=0$.
All $M-\mathfrak r(P)$ simple times are zeros of $\mathcal R$, proving
\eqref{rank:eq:degree-sensitive}.
Since $c_1=b_2$, one has $q\le N-3$.
Proposition~\ref{rank:prop:fixed-locus} supplies the fixed-locus bounds,
giving all stated cutoffs, including $h_4=4$.
For the refinement, apply a fixed heat translation to put the base source
on the slice; it preserves rank, mass, $b_3$, and kernel degrees.
There $\delta b_2=0$ and
$c_3=3b_3^2/[2N(N-1)(N-2)]$ forces $\delta b_3=0$ when $b_3\ne0$.
For $N=3$ the kernel is zero; otherwise $q\le N-4$, and
\eqref{rank:eq:degree-sensitive} gives $\mathfrak r(P)\ge2(N-1)$.
\end{proof}

For example, if the specified event is the only repeated zero of the complete
complex-time discriminant, an ordinary triple event is regular for $N\ge4$,
an ordinary two-double event is regular for $N\ge5$, and an isolated
quadruple event is regular for $N\ge6$.  Here ``ordinary'' means one exact
triple root, or two distinct exact double roots, with all other spatial roots
simple.  The quartic two-double case cannot be globally isolated; see
Appendix~\ref{app:local-rank}.

\begin{corollary}[Local inversion from the collision-time multiset]
\label{metric:cor:local-inverse}
If $D\mathcal C_N(P_0)$ has rank $N-1$, then there are a source neighborhood
$U$ of $P_0$ and $C_U<\infty$ such that
\[
 \|P-Q\|_\infty\le C_U d_{\mathrm{time}}(P,Q),
 \qquad P,Q\in U.
\]
The neighborhood may contain sources whose records have repeated roots.
\end{corollary}
\begin{proof}
Choose $N-1$ record coordinates whose differential at $P_0$ is invertible,
and shrink $U$ so that their projection is biholomorphic on one inverse
branch.  The inverse has bounded derivative on a smaller convex output ball,
so source distance is bounded by the complete record-coefficient distance.
Proposition~\ref{metric:prop:comparison} then gives the stated timing bound.
Individual repeated times need not admit holomorphic labels.
\end{proof}


\section{Inverse moduli in coefficient and timing metrics}\label{sec:stability}

Having established generic recovery and quantitative regularity beyond the
squarefree locus, we compare two natural metrics on the same observation.  The
coefficient metric on the monic time discriminant is algebraically regular
through multiple roots and supports the semialgebraic contact-order theory
below.  The bottleneck metric \eqref{eq:time-bottleneck} instead measures the
actual displacement of the complete collision-time multiset.  These metrics
are equivalent on compact squarefree record families but have different
singular exponents.  The source metric remains the orbit distance
\eqref{eq:orbit-distance}.

\subsection{An arc criterion for the quotient inverse modulus}
We work over real coordinates when applying semialgebraic geometry; complex
coordinates are split into real and imaginary parts. The following proposition
is a pair-space form of the classical semialgebraic \L{}ojasiewicz principle.
Its proof uses only semialgebraic selection and one-variable growth
\cite[Chapter~2]{BCR}; see also \cite{LeePham2022,BasuMohammadNezhad2024}.
A positive semialgebraic germ $h(t)\to0$ has
$h(t)=a t^r+o(t^r)$ with $a>0$ and $r\in\mathbb Q_{>0}$; we write
$\ord h=r$.  For a nonzero real- or complex-valued convergent Puiseux germ,
$\ord$ denotes its lowest exponent, and we set $\ord 0=+\infty$; for a
nonnegative germ this agrees with the preceding convention.

\begin{proposition}[Arc characterization of inverse moduli]\label{mod:prop:arcs}
Fix semialgebraic source and target norms. Let a finite group $G$ act by
linear source-norm isometries preserving a nonempty compact semialgebraic
$K\subset\R^d$, and let $F:K\to\R^q$ be continuous, semialgebraic and
$G$-invariant. Set
$\delta(x,y)=\min_{g\in G}\|x-gy\|$ and
$\epsilon(x,y)=\|F(x)-F(y)\|$.
Assume $F(x)=F(y)$ exactly when $\delta(x,y)=0$, and that $K/G$ is infinite.
Then
\begin{equation}\label{mod:eq:omega}
 \omega_K(t)=\max\{\delta(x,y):x,y\in K,\ \epsilon(x,y)\le t\}
\end{equation}
satisfies $\omega_K(t)\sim at^{\alpha_K}$ for some $a>0$ and
$\alpha_K\in\mathbb Q_{>0}$, and
\begin{equation}\label{mod:eq:arc-ratio}
 \alpha_K
 =\max\{\alpha>0:\delta\le C\epsilon^\alpha\text{ on }K\times K
                         \text{ for some }C<\infty\}
 =\min_{\gamma}\frac{\ord\delta(\gamma)}{\ord\epsilon(\gamma)}.
\end{equation}
The minimum is attained over continuous semialgebraic arc pairs with
positive residual tending to zero; their coordinates are convergent Puiseux germs.
\end{proposition}
\begin{proof}
Tarski--Seidenberg and compactness give the semialgebraic maximum;
separation gives $\omega_K(t)\to0$. Since $K/G$ is in bijection with the
infinite compact image $F(K)$, it is positive for $t>0$. One-variable
growth \cite[Chapter~2]{BCR} yields $\omega_K(t)\sim at^{\alpha_K}$.
The definition gives $\delta\le C\epsilon^{\alpha_K}$, first at small
residuals and then globally by bounded diameter. Any admissible exponent
is at most $\alpha_K$, and every arc ratio is at least $\alpha_K$.
Semialgebraic selection chooses maximizing pairs $\gamma(t)$, continuous
and Puiseux after restriction. If $\epsilon(\gamma(t))\sim bt^s$, then
$\epsilon\le t$ gives $s\ge1$, while the proved inverse bound gives
$\alpha_K\ge s\alpha_K$. Thus $s=1$, proving attainment.
\end{proof}
For finite $K/G$, either $\delta\equiv0$ or the finite image has positive
minimum separation; every positive exponent is valid and there are no
positive-residual arcs tending to zero. If the separation hypothesis fails,
a pair with $\epsilon=0<\delta$ rules out every positive inverse exponent.

\begin{corollary}[Local arc test and individual obstructions]\label{mod:cor:local}
Let $\delta,\epsilon$ be continuous nonnegative semialgebraic functions near
a point of a semialgebraic set, with the same zero set there. For rational
$p>0$, failure of $\delta^p\le C\epsilon$ on every neighborhood yields a
semialgebraic arc tending to that point with
$\delta>0$ and $\epsilon=o(\delta^p)$. Conversely such an arc precludes the
local inequality. Separately, on any arc pair for any invariant observation,
if $\delta\asymp t^r$ and $\epsilon=O(t^s)$ with $r,s>0$, every uniform
inverse exponent valid along that pair is at most $r/s$. This last statement
does not require orbit separation on the surrounding set.
\end{corollary}
\begin{proof}
Failure supplies points approaching the base point with $\delta>0$ and
$\epsilon/\delta^p\to0$. Semialgebraic curve selection on this quotient's
graph \cite[Chapter~2]{BCR} gives the required arc; continuity and equality
of the zero sets force $\delta\to0$. Puiseux reparametrization normalizes
its positive order to one. The converse is immediate. On an obstruction
arc, $\delta\le C\epsilon^\alpha$ would give
$ct^r\le C't^{s\alpha}$, hence $\alpha\le r/s$; a zero residual with
positive source distance excludes every estimate.
\end{proof}

Apply Proposition~\ref{mod:prop:arcs} with $G=\{1,\iota\}$ and
$F=\mathcal C_N$ only where full orbit separation is proved, in particular
in degrees three, four and five. Restricting its maximum and selection to
$(x,x_*)$ gives the pointed version when the corresponding zero sets agree;
a two-point exponent cannot exceed the pointed exponent. Higher-degree
obstructions need only the individual-arc part of
Corollary~\ref{mod:cor:local}, not unrestricted orbit separation.

\subsection{Pointed laws at Hermite heat profiles in two data metrics}

For a source $P=z^N+\sum_{j=2}^Nb_jz^{N-j}$, let
\[
 \rho(P)=\max_i|\tau_i(P)|,
 \qquad
 B(P)=\max_{2\le j\le N}|b_j|^{2/j}.
\]
Both quantities scale by $|\lambda|^2$ under $S_\lambda$.

\begin{theorem}[Weighted collision-radius equivalence]
\label{metric:thm:radius}
For every $N\ge3$ there are constants
$0<\underline a_N\le\overline a_N<\infty$ such that
\begin{equation}\label{metric:eq:radius}
 \underline a_N B(P)\le\rho(P)\le\overline a_N B(P)
\end{equation}
for every $P\in\mathcal P_N$.  Consequently,
\[
 |b_j|\le(\underline a_N)^{-j/2}\rho(P)^{j/2},
 \qquad 2\le j\le N.
\]
\end{theorem}
\begin{proof}
If $\rho(P)=0$, all record coefficients vanish.  Thus $b_2=c_1=0$, and
\eqref{tri:eq:triangle} successively gives $w_j=0$; hence $P=z^N$.
The compact weighted sphere $\Sigma_N=\{P:B(P)=1\}$ excludes this source.
Continuity of polynomial roots therefore gives
\[
 0<\underline a_N:=\min_{\Sigma_N}\rho
 \le\max_{\Sigma_N}\rho=:\overline a_N<\infty.
\]
For $B(P)>0$, apply these bounds to $S_{B(P)^{-1/2}}P$ and use the common
scaling of $B$ and $\rho$.  The case $B(P)=0$ is immediate.
\end{proof}

\begin{theorem}[Optimal pointed exponent at Hermite heat profiles]
\label{thm:pointed}
For every \(N\ge3\) and \(s\in\C\), there are a neighborhood \(U\) of
\(P_*=K_N(z,s)\) and a constant \(C\) such that
\begin{equation}\label{eq:pointed}
 \|P-P_*\|_\infty
 \le C\|\mathcal C_N(P)-\mathcal C_N(P_*)\|_\infty^{1/2},
 \qquad P\in U.
\end{equation}
The exponent \(1/2\) cannot be increased.  The statement includes the
collapsed endpoint $s=0$, where $P_*=z^N$.  For \(N=2\), the pointed
exponent is \(1\).
\end{theorem}

Since \(K_N(z,s)\) is fixed by the half-turn, the left-hand side of
\eqref{eq:pointed} is exactly \(d_\iota(P,P_*)\).

For the timing metric, the pointed powers are different and can be determined
in every degree.

\begin{theorem}[Sharp pointed timing laws at Hermite profiles]
\label{metric:thm:hermite-pointed}
Fix $N\ge3$ and $s\in\C$, put $P_s=K_N(\cdot,s)$, and set
\[
 \rho_s(P)=d_{\mathrm{time}}(P,P_s)
 =\max_i|\tau_i(P)+s|.
\]
For $\rho_s(P)\le1$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item On the full source space,
\[
 d_\iota(P,P_s)\le C_{N,s}\rho_s(P),
\]
and the optimal pointed power exponent is $1$.
\item On the affine heat slice $b_2(P)=Ms$,
\[
 d_\iota(P,P_s)\le C'_{N,s}\rho_s(P)^{3/2},
\]
and the optimal pointed power exponent is $3/2$.
\end{enumerate}
For real $s<0$, both sharpness statements remain valid within polynomials
having $N$ distinct real roots.
\end{theorem}
\begin{proof}[Proof of Theorems~\ref{thm:pointed} and \ref{metric:thm:hermite-pointed}]
Fixed heat translation preserves the local coefficient and orbit norms up to
constants and translates the record, so first take $s=0$.
For coefficient data, write $P=e^{\sigma\partial_z^2/2}Q$ as in
\eqref{tri:eq:slice}. The triangular hierarchy gives
$c_j(Q)=\gamma_{N,j}w_j^2+O(\|w\|_\infty^3)$, uniformly for $3\le j\le N$.
Choosing a largest $|w_j|$ yields $\|\mathcal C_N(Q)\|_\infty\ge c\|w\|_\infty^2$.
Since $\sigma=c_1(P)/M$ and record translation is polynomial, this gives
\eqref{eq:pointed} in the original local coordinates.
For timing data, Theorem~\ref{metric:thm:radius} gives
$|b_j|\le C\rho_0(P)^{j/2}$; the first possible index is $2$ on the full
space and $3$ when $b_2=0$. For $\rho_0\le1$, these are the stated upper bounds.

One family proves both the coefficient and fixed-slice sharpness. For real $u>0$,
\[
 P_u=e^{s\partial_z^2/2}(z^N+uz^{N-3}),\qquad
 d_\iota(P_u,P_s)\asymp u,
\]
while the nonzero $\gamma_{N,3}$ and vanishing linear observation give
$\|\mathcal C_N(P_u)-\mathcal C_N(P_s)\|_\infty\asymp u^2$.
Parabolic scaling gives
$\rho_s(P_u)=\rho(z^N+z^{N-3})u^{2/3}$, with a positive factor by
Theorem~\ref{metric:thm:radius}. These orders force respectively the powers
$1/2$ and $3/2$. For full-space timing sharpness, $K_N(\cdot,s+h)$ changes
all times by $|h|$ and $b_2$ by $M|h|$.
When $s<0$ is real, sufficiently small real perturbations preserve all
simple real roots. For $N=2$, use $D_{z^2+b_2}(t)=-4(t+b_2)$.
\end{proof}

\begin{remark}[Coefficient, initial-root, pointed, and two-point metrics]
\label{metric:rem:source-metrics}
The power $3/2$ is pointed and heat-slice restricted; it is not a uniform
two-point exponent.  The source metric in the two preceding theorems is the
coefficient norm.  At the collapsed source $z^N$, the root-matching metric
$d_{\mathrm{root}}$ defined in Remark~\ref{prop:root-transfer} satisfies
\[
 d_{\mathrm{root}}(P,z^N)=R_{\mathrm{src}}(P)
 :=\max_{P(\zeta)=0}|\zeta|.
\]
Vieta's formulas and the
monic Cauchy--Fujiwara bound give
\[
 B(P)\le
 \left(\max_{2\le j\le N}\binom Nj^{2/j}\right)R_{\mathrm{src}}(P)^2,
 \qquad R_{\mathrm{src}}(P)\le2B(P)^{1/2}.
\]
Hence Theorem~\ref{metric:thm:radius} yields
$R_{\mathrm{src}}(P)\asymp_N\sqrt{d_{\mathrm{time}}(P,z^N)}$; the pointed
power for the initial-root metric at collapse is therefore $1/2$, not $1$.
Near a noncollapsed Hermite profile with simple spatial roots, coefficient and
initial-root metrics are locally bi-Lipschitz.
\end{remark}

The pointed laws do not control arbitrary pairs of nearby initial conditions.
Distinct points can cancel the leading coefficient observation, and the
optimal two-point exponent becomes smaller.  Degrees four and five already
display two different sharp coefficient-metric exponents.

\subsection{Quartic recovery and the sharp exponent 1/3}\label{q4:sec:quartic}

For quartics, write
\begin{equation}\label{q4:eq:quartic-source}
 P(z)=z^4+az^2+vz+b_4,\qquad w=b_4-\frac{a^2}{12}.
\end{equation}
The half-turn changes $v$ to $-v$ and fixes $a,w$.  Directly evolving the
polynomial and setting $s=t+a/6$ gives
\[
 F(z,s-a/6)=z^4+6sz^2+vz+3s^2+w.
\]
Its discriminant is
\begin{equation}\label{q4:eq:quartic-record}
 D_P(s-a/6)=27648s^6+1728v^2s^3-2304w^2s^2
           +864v^2ws+256w^3-27v^4.
\end{equation}
This exact identity is the quartic normal form used below.

\begin{proposition}[Polynomial observation coordinates]\label{q4:prop:normal}
On the quartic coefficient image, the full record $\mathcal C_4$ is
polynomially equivalent to
\begin{equation}\label{q4:eq:Psi}
 \Psi_4(a,v,w)=(a,v^2,w^2,v^2w,w^3).
\end{equation}
More precisely, there are polynomial maps between the two ambient output
spaces which restrict to mutual inverses on their images.  Consequently
record distances and differentials are comparable on bounded source sets.
\end{proposition}
\begin{proof}
Recover $a$ from the coefficient $[t^5]D_P=27648a$. Translate the known
polynomial by $t=s-a/6$. Its coefficients of $s^3,s^2,s$ give respectively
$v^2,w^2,v^2w$ after division by $1728,-2304,864$, and its constant
coefficient plus $27(v^2)^2$, divided by $256$, gives $w^3$. Thus the
extraction map is polynomial in the record coefficients. Conversely,
substitute the four extracted invariants into \eqref{q4:eq:quartic-record}
and undo the time translation; after the fixed normalization this
reconstructs $\mathcal C_4(P)$ polynomially. Both maps and the source change
\eqref{q4:eq:quartic-source}, together with its inverse, have bounded
derivatives on bounded polydiscs.
\end{proof}

\begin{corollary}[Complete quartic fibers]\label{q4:cor:fibres}
Every fiber of \(\mathcal C_4\) is a single half-turn orbit.
\end{corollary}
\begin{proof}
The record determines \(a\).  The pair \((w^2,w^3)\) determines \(w\),
including \(w=0\), and \(v^2\) determines \(v\) up to sign.  The sign
change \(v\mapsto-v\) is exactly the half-turn.
\end{proof}

\begin{theorem}[Sharp uniform two-point H\"older recovery]\label{q4:thm:quartic-holder}
For every $R\ge1$ there is a finite computable $C_R$ such that any two
centered quartics $P,Q$, whose coordinates $(a,v,w)$ and
$(\widetilde a,\widetilde v,\widetilde w)$ in
\eqref{q4:eq:quartic-source} have maximum norm at most $R$, obey
\begin{equation}\label{q4:eq:holder}
 d_\iota(P,Q)\le C_R\norm{\mathcal C_4(P)-\mathcal C_4(Q)}_\infty^{1/3},
\end{equation}
where the source norm is the coefficient sup norm in $(b_2,b_3,b_4)$.
The exponent $1/3$ is optimal for a uniform two-point estimate on any
neighborhood of a point $v=w=0$.  This remains true on the locus of four
distinct real initial roots near $z^4-6z^2+3$.
\end{theorem}
\begin{proof}
\noindent\emph{Upper bound.}
Let $\epsilon=\norm{\Psi_4(a,v,w)-\Psi_4(a',v',w')}_\infty$.
Since $(v-v')(v+v')=v^2-v'^2$,
\begin{equation}\label{q4:eq:square-bound}
 \min\{|v-v'|,|v+v'|\}\le\epsilon^{1/2}.
\end{equation}
The exact secant identity
\begin{equation}\label{q4:eq:cusp-secant}
 (w-w')^3=4(w^3-w'^3)-3(w+w')(w^2-w'^2)
\end{equation}
therefore gives
\[
 |w-w'|\le(4+6R)^{1/3}\epsilon^{1/3},\qquad |a-a'|\le\epsilon.
\]
Returning to $b_4$ gives
$|b_4-b_4'|\le |w-w'|+(R/6)|a-a'|$. By
Proposition~\ref{q4:prop:normal}, the explicitly polynomial extraction map
has Jacobian bounded by a computable constant $L_R$ on a record-coefficient
polydisc containing the bounded images, so
$\epsilon\le L_R\norm{\mathcal C_4(P)-\mathcal C_4(Q)}_\infty$.
For record difference at most one, the resulting first, square-root, and
cube-root terms are absorbed into a computable multiple of its cube root;
for larger differences use the bounded source diameter. This proves
\eqref{q4:eq:holder} with a finite computable $C_R$, without a genericity
assumption.

\smallskip\noindent\emph{Sharpness.}
For sharpness fix $a=a_0$, put $v=0$, and take $w=\pm u$.  Both polynomials
are half-turn fixed, their source distance is $2|u|$, and
\eqref{q4:eq:quartic-record} gives the exact identity
\begin{equation}\label{q4:eq:sharp-difference}
 D_{P_+}(t)-D_{P_-}(t)=512u^3.
\end{equation}
An exponent $\alpha>1/3$ would force
$2|u|\le C512^\alpha|u|^{3\alpha}$ for arbitrarily small nonzero $u$,
which is impossible.  At $a_0=-6$ the polynomials are
\[
 P_\pm=z^4-6z^2+3\pm u.
\]
For $0<u<1$, their squared roots are
$3\pm\sqrt{6\mp u}$, both positive and distinct; hence each has four
distinct real roots.  This proves the real-rooted assertion as well. The pair has source and
record orders $1$ and $3$, respectively, so it attains the contact ratio
$1/3$ in Proposition~\ref{mod:prop:arcs}.
\end{proof}

\begin{remark}[A coefficient-sharp pair need not be timing-sharp]
\label{metric:rem:quartic-pair}
For the sharpness pair used above,
\[
 P_\pm(z)=z^4+az^2+\frac{a^2}{12}\pm u,\qquad u>0,
\]
one has exactly
\[
 d_\iota(P_+,P_-)=2u,
 \qquad
 \|\mathcal C_4(P_+)-\mathcal C_4(P_-)\|_\infty=\frac{u^3}{54},
 \qquad
 d_{\mathrm{time}}(P_+,P_-)=\sqrt{\frac u3}.
\]
Indeed, after the common shift $s=t+a/6$,
\[
 D_\pm(s-a/6)=256(3s^2\pm u)(6s^2\mp u)^2.
\]
After division of the six time roots by $\sqrt u$, the two multisets are
\[
 \{\pm i/\sqrt3,\ \pm1/\sqrt6,\ \pm1/\sqrt6\}
 \quad\hbox{and}\quad
 \{\pm1/\sqrt3,\ \pm i/\sqrt6,\ \pm i/\sqrt6\},
\]
with the short roots repeated.  A direct six-point matching has optimal
bottleneck $1/\sqrt3$.  Thus the coefficient contact ratio $1/3$ becomes
timing contact ratio $2$; this pair does not determine the optimal uniform
quartic timing exponent.
\end{remark}

\begin{remark}[Pairwise and pointwise exponents are different]
At a fixed base point $(a_0,0,0)$, comparison only with that base point gives
a $1/2$ exponent, since \eqref{q4:eq:Psi} directly controls $v^2$ and $w^2$.
The exponent $1/3$ concerns \emph{all pairs} of nearby points.  The pair
$w=+u,-u$ cancels the quadratic observation and leaves only a cubic
difference.

Away from $v=0$, the quotient inverse is locally Lipschitz:
$w=(v^2w)/v^2$ and the sign of $v$ is fixed locally.  Near $v=0,w\ne0$,
use $w=w^3/w^2$ together with \eqref{q4:eq:square-bound}; the optimal uniform
local quotient exponent is $1/2$.  The path $v\to0$ with fixed nonzero
$w$ proves its sharpness.  Optimality in this section is for the
\emph{coefficient norm of the time discriminant}; no identical optimal
exponent is asserted for a root-matching metric on the times themselves.
\end{remark}


\subsection{Quintic recovery and the sharp exponent 1/4}\label{q5:sec:quintic}

\begin{theorem}[Complete quintic recovery and stability]\label{q5:thm:quintic}
For $N=5$ and
$P=z^5+a z^3+b z^2+c_0z+d_0$, define
\begin{equation}\label{q5:eq:source-change}
 c=c_0-\frac{3a^2}{20},\qquad d=d_0-\frac{ab}{10}.
\end{equation}
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \emph{Fiber recovery.} Every fiber of $\mathcal C_5$ is precisely
 \(\{P,\iota P\}\) as a set.
 \item \emph{Rank stratification.} The critical set is exactly $b=d=0$,
 equivalently $b_3=b_5=0$. The differential has rank $4$ off that plane,
 rank $2$ on the plane where $c\ne0$, and rank $1$ where $b=c=d=0$.
 \item \emph{Uniform stability and sharpness.} For every $R\ge1$ there is
 $C_R<\infty$ such that
 \begin{equation}\label{q5:eq:holder}
  d_\iota(P,Q)\le C_R\norm{\mathcal C_5(P)-\mathcal C_5(Q)}_\infty^{1/4}
 \end{equation}
 whenever both initial coefficient vectors have norm at most $R$.
 The exponent $1/4$ cannot be replaced by any larger exponent on a
 neighborhood of a real-rooted Hermite profile $K_5(z,-\tau)$ with
 $\tau>0$. This remains true when
 both initial polynomials are required to have five simple real roots.
\end{enumerate}
\end{theorem}

The cancellation mechanism behind the quintic sharpness also produces a
fourth-order obstruction in every degree \(N\ge5\); this is treated in
Subsection~\ref{sec:fourth-order}.

Let $Q(z)=z^5+bz^2+cz+d$. Direct differentiation gives
\begin{equation}\label{q5:eq:heat-quintic}
 F_Q(z,t)=z^5+10tz^3+bz^2+(15t^2+c)z+bt+d.
\end{equation}
The coordinates \eqref{q5:eq:source-change} satisfy
$P=e^{a\partial_z^2/20}Q$, hence
\begin{equation}\label{q5:eq:translation}
 D_P(t)=D_Q(t+a/10).
\end{equation}
The coefficient of $t^9$ in $D_P/86400000$ is $a$.
Therefore recovering $a$ and translating time are polynomial operations
on the observed coefficient vector.

Define the following eight polynomials of $(b,c,d)$:
\begin{align}
 f_1&=b^2,&f_2&=c^2,\label{q5:eq:f12}\\
 f_3&=6b^2c+25d^2,\label{q5:eq:f3}\\
 f_4&=27b^4+7200bcd+320c^3,\label{q5:eq:f4}\\
 f_5&=45b^3d+54b^2c^2-250cd^2,\label{q5:eq:f5}\\
 f_6&=243b^4c-1125b^2d^2-1200bc^2d-320c^4,\label{q5:eq:f6}\\
 f_7&=27b^6-450b^3cd-40b^2c^3-6250bd^3+5000c^2d^2,\label{q5:eq:f7}\\
 f_8&=108b^5d-27b^4c^2+2250b^2cd^2-1600bc^3d+256c^5+3125d^4.
 \label{q5:eq:f8}
\end{align}
Let $f=(f_1,\ldots,f_8)$. Its half-turn is
$\iota(b,c,d)=(-b,c,-d)$.  The first two invariants record the square data
for $b$ and $c$.  The invariants $f_3,\ldots,f_6$ supply the mixed information
used to recover $d$, determine the rank strata, and eliminate the remaining
sign alternative in the fiber analysis.  The invariant $f_7$ enters the most
degenerate rank and arc cases, while $f_8$ completes the coefficient record.

Since the monic quintic discriminant is the resultant with its derivative,
expansion of the Sylvester determinant gives
\begin{align}\label{q5:eq:disc-quintic}
 D_Q(t)={}&86400000t^{10}+2160000 f_1t^7-1440000 f_2t^6
             +72000 f_3t^5\notag\\
          &-100f_4t^4+1200f_5t^3-20f_6t^2+4f_7t+f_8.
\end{align}
The coefficients at $t^9,t^8$ vanish. Recovery of $a$ and the time translation
\eqref{q5:eq:translation}, together with the nonzero displayed multipliers,
make the full observation polynomially equivalent on its image to
$(a,f(b,c,d))$. These coordinate maps and their inverses are Lipschitz on
bounded sets.

\subsubsection{Fiber separation and rank stratification}

\begin{proof}[Proof of the fiber assertion in Theorem~\ref{q5:thm:quintic}]
Suppose $f(b,c,d)=f(\widetilde b,\widetilde c,\widetilde d)$. If $b=0$,
then $\widetilde b=0$ by $f_1$.  The values of $f_2=c^2$ and
$f_4=320c^3$ determine $c$ uniquely, including $c=0$.  The value of $f_3$
determines $d^2$, giving exactly the half-turn ambiguity.

Suppose $b\ne0$. After a half-turn, take $\widetilde b=b$.
Equality of $f_2$ gives $\widetilde c=c$ or $\widetilde c=-c$. If
$\widetilde c=c$, then $f_3$ gives $\widetilde d^{\,2}=d^2$. For
$c\ne0$, $f_4$ determines $d$ linearly; for $c=0$, $f_5=45b^3d$ does so.
Thus $\widetilde d=d$.

It remains to exclude $\widetilde c=-c$ with $c\ne0$. Equality of
$f_3,f_4$ gives
\begin{equation}\label{q5:eq:flip}
 \widetilde d^{\,2}-d^2=\frac{12}{25}b^2c,\quad
 d+\widetilde d=-\frac{4c^2}{45b},\quad
 d-\widetilde d=\frac{27b^3}{5c}.
\end{equation}
Substitution into the difference of $f_6$ gives
\begin{align*}
 f_6(b,c,d)-f_6(b,-c,\widetilde d)
 &=486b^4c-1125b^2(d^2-\widetilde d^{\,2})
   -1200bc^2(d-\widetilde d)\\
 &=-5454b^4c\ne0,
\end{align*}
a contradiction. Recovery of $a$ and \eqref{q5:eq:translation} now yield
the full assertion. This determines each fiber as a set; no assertion
about local multiplicities at singular points is needed here.
\end{proof}

\begin{proof}[Proof of the rank assertion in Theorem~\ref{q5:thm:quintic}]
It suffices to determine the rank of $Df$, since $a$ supplies one additional
independent coordinate. If $b\ne0$, a kernel vector has $\delta b=0$
by $f_1$. When $c\ne0$, $f_2$ gives $\delta c=0$, and $f_3$ gives
$\delta d=0$ if $d\ne0$; if $d=0$, the $d$ derivative of $f_4$ is
$7200bc\ne0$. When $c=0,d\ne0$, the $c$ derivative of $f_4$ is
$7200bd\ne0$; then $f_3$ fixes $\delta d$. At $c=d=0$, $f_3$ fixes
$\delta c$ and $f_5$ fixes $\delta d$ through $45b^3\ne0$.

If $b=0,d\ne0,c\ne0$, use $f_2,f_3,f_4$ successively to eliminate
$\delta c,\delta d,\delta b$. If $b=c=0,d\ne0$, use $f_3,f_5,f_7$:
the relevant derivatives are $50d$, $-250d^2$, and $-6250d^3$.
Thus $Df$ has rank $3$ off $b=d=0$.

On $b=d=0$, every derivative in either odd coordinate vanishes.
The remaining $c$ derivative is nonzero for $c\ne0$, since $f_2=c^2$,
and vanishes at $c=0$. The asserted full ranks follow.
\end{proof}

For exact reconstruction, recover $a$, remove its time translation and
choose roots of $b^2=f_1$, $c^2=f_2$ and
$d^2=(f_3-6b^2c)/25$. Testing these at most eight candidates against all
eight invariants leaves exactly one half-turn orbit for a valid record,
without division by a potentially vanishing quantity.

\subsubsection{The optimal uniform exponent}

\paragraph{Local refinements away from the origin.}

\begin{lemma}[Square invariants of an odd vector]\label{q5:lem:square}
For $x,y\in\C^m$,
\[
 \min\{\norm{x-y}_\infty,\norm{x+y}_\infty\}
 \le 4\norm{xx^{\mathsf T}-yy^{\mathsf T}}_\infty^{1/2}.
\]
Here the transpose is not conjugated and the matrix norm is the largest
absolute value of an entry.
\end{lemma}
\begin{proof}
Put $\epsilon=\norm{xx^{\mathsf T}-yy^{\mathsf T}}_\infty$ and,
after interchanging $x,y$, let $R=\|x\|_\infty\ge\|y\|_\infty$.
The case $R=0$ is immediate. Choose $i$ with $|x_i|=R$ and the sign of
$y$ so that $|x_i+y_i|\ge R$. Then $|x_i-y_i|\le\epsilon/R$ and
$|x_i(x_j-y_j)|\le\epsilon+|x_i-y_i||y_j|\le2\epsilon$.
Consequently $\|x-y\|_\infty\le\min(2R,2\epsilon/R)\le2\sqrt\epsilon$,
which implies the stated bound.
\end{proof}

Away from $b=d=0$, the already proved rank condition gives a local
Lipschitz inverse after choosing one half-turn representative.
At a fixed point $(0,c_*,0)$ with $c_*\ne0$, the variables
\[
 c,\quad b^2,\quad bd,\quad d^2
\]
are locally analytic functions of the observed coordinates:
first obtain $c$ from $f_2$, then $b^2$ from $f_1$, $d^2$ from $f_3$,
and $bd$ from $f_4$. Lemma~\ref{q5:lem:square} gives a local inverse
estimate with exponent $1/2$ in the orbit distance.
We now prove the exponent $1/4$ near $(0,0,0)$; parabolic dilation will
then extend it to bounded sets, without using the preceding refinements.

\paragraph{Arc criterion.}

The quintic half-turn induces
\(
 \iota(b,c,d)=(-b,c,-d)
\);
in the next display, \(d_\iota\) denotes the corresponding max-norm orbit
distance on \(\C^3\). For two source points $(b,c,d)$ and
$(\widetilde b,\widetilde c,\widetilde d)$, set
\[
 \delta:=d_\iota\bigl((b,c,d),(\widetilde b,\widetilde c,\widetilde d)\bigr),
 \qquad
 \epsilon:=\left\|f(b,c,d)-f(\widetilde b,\widetilde c,\widetilde d)\right\|_\infty,
\]
and, for $1\le i\le8$, define
\[
 \Delta f_i:=f_i(b,c,d)-f_i(\widetilde b,\widetilde c,\widetilde d).
\]
Assume for contradiction that the local $1/4$ estimate fails.
The fiber assertion identifies the zero sets of $\delta$ and $\epsilon$.
Corollary~\ref{mod:cor:local}, applied in real and imaginary coordinates with
$p=4$, gives convergent Puiseux arcs with $\epsilon=o(\delta^4)$.
Normalize by the positive order of $\delta$ to obtain arcs
$(b,c,d),(\widetilde b,\widetilde c,\widetilde d)\to0$ such that
\begin{equation}\label{q5:eq:arc-assumption}
 \ord\delta=1,\quad
 \ord\bigl(f_i(b,c,d)-f_i(\widetilde b,\widetilde c,\widetilde d)\bigr)>4
 \quad(1\le i\le8),
\end{equation}
where $\delta$ is their orbit distance.  The orbit distance is the minimum
of two semialgebraic sup norms.  After subdividing the selected arc into
finitely many semialgebraic subarcs and retaining one, the same one of these
two representatives realizes that minimum identically.  Applying one fixed
half-turn to the second arc only exchanges the two representatives, so this
property is preserved throughout the argument.

\paragraph{Midpoint variables and exact identities.}

Set $\ord(0)=+\infty$. Apply that fixed half-turn, if necessary, so that
$\ord(b-\widetilde b)\ge\ord(b+\widetilde b)$. From $f_1$,
\begin{equation}\label{q5:eq:balign}
 \ord(b-\widetilde b)>2,\qquad
 \ord(b-\widetilde b)>4-p
 \quad\text{if }p:=\min\{\ord b,\ord\widetilde b\}\le2.
\end{equation}
Put
\begin{equation}\label{q5:eq:midpoints}
 \begin{aligned}
  h&=c-\widetilde c, & k&=(c+\widetilde c)/2,
  & Y&=d-\widetilde d, & \mu&=(d+\widetilde d)/2,\\
  q&=\ord h, & \eta&=\ord Y,
  & \rho&=\ord\mu, & r&=\min\{\ord d,\ord\widetilde d\}.
 \end{aligned}
\end{equation}
Since $\delta\ge|h|$, $q\ge1$, and $f_2$ implies
\begin{equation}\label{q5:eq:kh}
 \ord(kh)>4.
\end{equation}
All individual source coordinates tend to zero, so all their finite
orders are strictly positive.

Temporarily use the common first coordinate $b$, and denote
$E_i=f_i(b,c,d)-f_i(b,\widetilde c,\widetilde d)$. Direct expansion gives
\begin{align}
 E_3&=6b^2h+50\mu Y,\label{q5:eq:e3}\\
 E_4&=7200b(h\mu+kY)+80h^3+960hk^2,\label{q5:eq:e4}\\
 E_5+10kE_3&=45b^3Y-250h(\mu^2+Y^2/4)+168b^2kh,\label{q5:eq:e5}\\
 E_7+\frac{b^2}{16}E_4-200(k^2+h^2/4)E_3
 &=-6250b(3\mu^2Y+Y^3/4)-305b^2h^3\notag\\
 &\quad+kh(-1260b^2k+2500Y^2+10000\mu^2).
 \label{q5:eq:e7}
\end{align}
No equality of $b$ and $\widetilde b$ is assumed; the replacement errors are
estimated at the points where these identities are used.

\paragraph{Case \texorpdfstring{$q=1$}{q=1}: an attempted sign change of the even coordinate.}

Here $\ord c=\ord\widetilde c=1$, $\widetilde c\sim-c$, and
$\ord(c+\widetilde c)>3$.  We first show $p<1$. If $p\ge1$, equation $f_3$
implies $\ord(d^2-\widetilde d^{\,2})\ge3$. If $r\le1$, then
$\widetilde d\sim\pm d$. In $\Delta f_5$ the term
$-250c(d^2+\widetilde d^{\,2})$ has order $1+2r$, strictly smaller than
the order of $45(b^3d-\widetilde b^{\,3}\widetilde d)$, and all other
terms have larger order. This contradicts \eqref{q5:eq:arc-assumption}.
Thus $r>1$. But now in $\Delta f_4$ the term
$320(c^3-\widetilde c^{\,3})$ has order $3$, whereas
$bcd-\widetilde b\widetilde c\widetilde d$ has order greater than $3$ and
$b^4-\widetilde b^{\,4}$ has order greater than $4$. This is again a
contradiction. Hence $p<1$.

By \eqref{q5:eq:balign}, the error made by replacing $\widetilde b$ with
$b$ has order $>4-p$.  In the $f_3$ and $f_4$ differences its additional
terms have orders $>4$ and $>5-p+r>4$, respectively.  The corresponding
errors in $b^3d$ and $b^2d^2$ are still higher.  Consequently the leading
terms obtained from \eqref{q5:eq:e3}--\eqref{q5:eq:e5} are valid, and the
$f_4$ and $f_3$ differences successively imply
\begin{equation}\label{q5:eq:q1leading}
 d+\widetilde d\sim-\frac{4c^2}{45b},\qquad
 d-\widetilde d\sim\frac{27b^3}{5c}.
\end{equation}
Thus $\ord(d+\widetilde d)=2-p$ and
$\ord(d-\widetilde d)=3p-1$, forcing $p>1/3$.
If $p\le3/4$, exact expansion gives
$\Delta f_6+45b^2\Delta f_3=513b^4h-300bh^2Y+\mathcal E$ with
$\ord\mathcal E>4p+1$; here $r=3p-1$, $\ord k>3$, and
$\ord(\widetilde b-b)>4-p$. By \eqref{q5:eq:q1leading}, the explicit
terms have leading term $-5454b^4c$. Since $\ord(\Delta f_3)>4$, its
order is $4p+1\le4$, a contradiction.
If $p>3/4$, the leading term of $\Delta f_5$ is instead
$-(80/81)c^5/b^2$, of order $5-2p<4$: its competing term
$-3402b^6/c$ has order $6p-1>5-2p$.
The same replacement-error estimates justify this comparison.
Thus the case $q=1$ is impossible.

\paragraph{Case \texorpdfstring{$q>1$}{q>1}: an attempted relative sign change of the odd coordinates.}

The two fixed representative distances and \eqref{q5:eq:balign} give
\begin{equation}\label{q5:eq:metric-order}
 \eta\le1,\qquad \min(p,\rho)\le1,\qquad
 \max\{\eta,\min(p,\rho)\}=1.
\end{equation}
These conditions also hold if $b$ or $h$ is identically zero, with infinite
orders interpreted in the usual way.

The replacement errors in $E_3$ and $E_5$ have order greater than $4$:
they contain a factor $b^2-\widetilde b^{\,2}$ or
$(b^3-\widetilde b^{\,3})\widetilde d$, and
\eqref{q5:eq:balign} supplies the required order.  Hence these two midpoint
identities may be used directly in both subcases below.

Suppose first that $\rho\le\eta$. Then \eqref{q5:eq:metric-order}
forces $\eta=1$ and $\rho\le1$.
Equation \eqref{q5:eq:e3} has leading order at most $2$; its two terms must
cancel, so
\begin{equation}\label{q5:eq:sigma-low}
 \rho+1=2p+q,\qquad \rho>2p,\qquad p<1/2.
\end{equation}
In \eqref{q5:eq:e5}, the term $45b^3Y$ has order $3p+1<4$.
The two other potentially relevant orders are $q+2\rho$ and $q+2$;
both are strictly greater than $3p+1$ by \eqref{q5:eq:sigma-low}.
The term involving $kh$ has order greater than $4$, a contradiction.

It remains that $\rho>\eta$. If $\eta=1$, then $p\le1$.
If $\eta<1$, then \eqref{q5:eq:metric-order} gives $p\ge1$, $\rho\ge1$,
with one equality. Equation \eqref{q5:eq:e3} forces $\rho+\eta>3$;
therefore $\rho>1$ and $p=1$. In either situation $p\le1$ and
$3p+\eta\le4$. The only possible cancellation of $45b^3Y$ in
\eqref{q5:eq:e5} is now with $-(125/2)hY^2$. Consequently
\begin{equation}\label{q5:eq:balance-q}
 q=3p-\eta>1.
\end{equation}
In particular, either $\eta=1$ and $2/3<p\le1$, or $\eta<1$ and
$p=1$. If $h$ is identically zero, this required cancellation is already
impossible.

For this final subcase, the only replacement error in $E_7$ that is not
automatically of order greater than $4$ is a multiple of
$(b-\widetilde b)\widetilde d^{\,3}$; it has order
$>4-p+3\eta$, which exceeds $p+3\eta$ because $p\le1$.  Likewise,
$b^2E_4$ differs from the corresponding actual combination only by terms
of order $>4+p+\ord\widetilde c+\ord\widetilde d$.  Thus the following
order comparison for \eqref{q5:eq:e7} is valid:
\[
\begin{array}{c|c}
 \text{term} & \text{order}\\ \hline
 bY^3 & p+3\eta\le4\\
 b\mu^2Y & p+2\rho+\eta>p+3\eta\\
 b^2h^3 & 11p-3\eta>p+3\eta\\
 kh\text{-terms} & >4.
\end{array}
\]
The coefficient of the first term is $-3125/2\ne0$, so it cannot cancel.
This contradicts \eqref{q5:eq:arc-assumption}.

All possible arc orders have been excluded. The curve-selection criterion
proves the uniform local $1/4$ estimate at the origin.

\paragraph{Compact sets, optimality, and noisy records.}

\begin{proof}[Completion of Theorem~\ref{q5:thm:quintic}]
\noindent\emph{Homogeneous globalization.}
Write $\delta(x,y)=d_\iota(x,y)$ on the heat slice. For $0<\lambda\le1$,
set $S_\lambda(b,c,d)=(\lambda^3b,\lambda^4c,\lambda^5d)$.
Each $f_i$ has weight $2i+4$, so
\[
 \delta(S_\lambda x,S_\lambda y)\ge\lambda^5\delta(x,y),\qquad
 \|f(S_\lambda x)-f(S_\lambda y)\|_\infty
 \le\lambda^6\|f(x)-f(y)\|_\infty.
\]
For any bounded set choose one fixed $\lambda$ taking it into the
neighborhood of the proved local bound. That bound gives
$\delta(x,y)\le C\lambda^{-7/2}\|f(x)-f(y)\|_\infty^{1/4}$.
Recovering $a$ and applying the bounded-set polynomial coordinate changes
following \eqref{q5:eq:disc-quintic} proves \eqref{q5:eq:holder}; the linearly
controlled $a$-difference is absorbed into the fourth-root bound on bounded sets.

\smallskip\noindent\emph{Sharpness and real-rootedness.}
For optimality take
\[
 Q_\pm(z)=z^5+uz^2\pm u.
\]
Their orbit distance is $2|u|$, while \eqref{q5:eq:disc-quintic} gives
\begin{equation}\label{q5:eq:exact-sharp}
 D_{Q_+}(t)-D_{Q_-}(t)=u^4(108000t^3-50000t)+216u^6.
\end{equation}
No exponent greater than $1/4$ can satisfy a uniform inverse estimate.
Fix $\tau>0$ and apply $e^{-\tau\partial_z^2/2}$ to both initial polynomials; this only
translates the time discriminants. The two resulting source differences,
before and after a half-turn, are $2u$ and $2u(z^2-\tau)$, respectively.
Their orbit distance remains comparable to $|u|$.
The limiting polynomial $K_5(z,-\tau)$ has simple real roots, and these
persist under sufficiently small real coefficient perturbations.
This proves the real-rooted optimality assertion. The attained ratio is
$1/4$ in the arc characterization of Proposition~\ref{mod:prop:arcs}.
\end{proof}

For a compact half-turn invariant source set $K\subset\mathcal P_5$ and
$P\in K$, suppose $\|y-\mathcal C_5(P)\|_\infty\le\epsilon$.
A minimizer $Q\in K$ of $\|\mathcal C_5(Q)-y\|_\infty$ exists by
compactness and has residual at most $\epsilon$. The triangle inequality
and Theorem~\ref{q5:thm:quintic} give
$d_\iota(P,Q)\le C_K(2\epsilon)^{1/4}$.

\subsection{A fourth-order obstruction in every degree \texorpdfstring{$N\ge5$}{N>=5}}\label{sec:fourth-order}

\begin{theorem}[Higher-degree fourth-order obstruction]\label{q5:thm:allN}
Let $N\ge5$ and $\tau>0$. For real $u$, set
\begin{equation}\label{q5:eq:universal-pair}
 P_\pm(z)=K_N(z,-\tau)+uK_{N-3}(z,-\tau)
                  \mathbin{\pm}uK_{N-5}(z,-\tau).
\end{equation}
For sufficiently small nonzero $u$, these are centered monic polynomials
with $N$ distinct real roots, and
\[
 d_\iota(P_+,P_-)\asymp |u|,\qquad
 \norm{\mathcal C_N(P_+)-\mathcal C_N(P_-)}_\infty=O(|u|^4).
\]
Consequently no uniform two-point inverse estimate with exponent
$\alpha>1/4$ in these metrics holds near $K_N(z,-\tau)$.
\end{theorem}

\begin{proof}
Put $Q_{A,B}(z)=z^N+Az^{N-3}+Bz^{N-5}$ and write $c_r(A,B)$ for its
normalized record coefficients. Half-turn invariance gives
$c_r(A,B)=c_r(-A,-B)$. A monomial surviving in
$c_r(u,u)-c_r(u,-u)$ therefore has odd powers of both $A$ and $B$.
The only possible quadratic term is $AB=w_3w_5$, excluded by the balance
rule of Theorem~\ref{tri:thm:triangle}, since $2\cdot5>3+5$.
Every surviving term has total degree at least four, so the complete
coefficient difference is divisible by $u^4$. Applying the fixed heat
translation $e^{-\tau\partial_z^2/2}$ yields $P_\pm$ and preserves this
order by \eqref{eq:heat-translation}.

The two source differences in \eqref{eq:orbit-distance} are respectively
$2uK_{N-5}(z,-\tau)$ and $2uK_{N-3}(z,-\tau)$.
Both have a nonzero leading coefficient, giving the asserted distance.
Finally $K_N(z,-\tau)=\tau^{N/2}\operatorname{He}_N(z/\sqrt\tau)$ has simple
real roots, and small real perturbations retain them. The exponent
obstruction follows from Corollary~\ref{mod:cor:local} with source order $1$
and record order at least $4$. This uses only the displayed pair, not an
unproved separation theorem in degree $N$.
\end{proof}

\subsection{A sextic obstruction below one quarter}\label{q6:sec:obstruction}

The fourth-order obstruction above is not sharp in degree six.  The following
weighted pair is arranged so that its source separation begins at order $8$,
while all coefficients of the collision record agree through order $35$.
For a real or complex parameter $u$, define
\begin{align*}
 Q_+(z;u)&=z^6+u^9z^3+u^8z^2-\frac4{45}u^7z+u^{14},\notag\\
 Q_-(z;u)&=z^6+u^9z^3-u^8z^2
       -\left(\frac4{45}u^7+\frac{81}{20}u^{19}\right)z
       +u^{14}-\frac{27}{40}u^{22}.
\end{align*}
For small positive $u$, their direct coefficient difference has maximum norm
$2u^8$, whereas the difference between $Q_+$ and $\iota Q_-$ has a
$z$-coefficient of order $u^7$.  Hence
\begin{equation*}
 d_\iota(Q_+,Q_-)=2u^8.
\end{equation*}
Expanding the exact discriminant difference in the parameter $u$ gives
\begin{equation*}
 \begin{split}
 D_{Q_+}(t)-D_{Q_-}(t)
  &=-\frac{5120}{243}u^{36}t^3
       \bigl(159727545t^4-87480t^2+8\bigr)+O(u^{38}).
 \end{split}
\end{equation*}
The remainder is coefficientwise in $t$: every coefficient of order below
$36$ vanishes, and the displayed order-$36$ polynomial is nonzero. Thus the
source order is $8$ and the record order is $36$, which yields the threshold
$8/36=2/9$.

\begin{theorem}[Sextic inverse obstruction]\label{q6:thm:obstruction}
No uniform two-point inverse estimate with exponent $\alpha>2/9$ holds on
a neighborhood of $z^6$.  The same obstruction holds on every neighborhood
of $K_6(z,-\tau)=e^{-\tau\partial_z^2/2}z^6$, $\tau>0$, even when both
initial polynomials are restricted to have six distinct real roots.
\end{theorem}
\begin{proof}
Along the displayed pair, an estimate with exponent $\alpha$ would imply
$u^8\le C u^{36\alpha}$ by the displayed source and record orders; therefore
$\alpha\le2/9$. This is the individual-arc obstruction of
Corollary~\ref{mod:cor:local}, not a proof that the minimum contact ratio is
$2/9$.
Apply $e^{-\tau\partial_z^2/2}$ to both initial polynomials.  This fixed
invertible coefficient map commutes with the half-turn, and its record is the
corresponding time translation.  The source and record orders are therefore
unchanged.  The limiting polynomial
$K_6(z,-\tau)=\tau^3\operatorname{He}_6(z/\sqrt\tau)$ has six distinct
real roots, and sufficiently small real perturbations preserve six distinct
real roots.  This proves the real-rooted assertion.
\end{proof}

The estimate $2/9$ is only a necessary upper bound for the sextic uniform
exponent.  The matching lower bound is not proved in this paper.


\section{Applications to rational Burgers flows}\label{sec:poles}

The collision discriminant is also the weighted pole-fusion record of a
normalized rational viscous Burgers flow.  We first transfer the inverse
theory on compact pole-free tubes and then prove a global positive-real
even-degree result.

\subsection{Normalized rational Burgers flows and weighted fusion records}
For \(P\in\mathcal P_N\), define
\[
 u_P(z,t):=-\frac{\partial_zF_P(z,t)}{F_P(z,t)}.
\]

\begin{proposition}[Normalized Burgers realization and identification]
\label{burg:prop:realization}
On the complement of the pole set,
\[
 (u_P)_t+u_P(u_P)_z=\tfrac12(u_P)_{zz},
\]
and the identity holds meromorphically.  Conversely, let \(A(z,t)\) be a
holomorphic family of monic degree-\(N\) polynomials on a connected time
domain containing \(0\), with \(A(z,0)=P(z)\).  If \(-A_z/A\) satisfies the
same Burgers equation, then \(A=F_P\).  Thus uniqueness is asserted only in
the normalized polynomial logarithmic-derivative class.

The map $\Psi(P)=-P'/P$ from $\mathcal P_N$ to its image
$\mathcal B_N$ is injective, and its differential is injective on
\(T_P\mathcal P_N=\C[z]_{\le N-2}\).  Moreover,
\[
 u_{\iota P}(z,t)=-u_P(-z,t).
\]
\end{proposition}
\begin{proof}
For $u=-A_z/A$,
\[
 u_t+uu_z-\tfrac12u_{zz}
 =-\partial_z\!\left(\frac{A_t-\tfrac12A_{zz}}{A}\right).
\]
Thus heat gives Burgers. Conversely the quotient is independent of $z$
and vanishes at infinity by monicity and the numerator's degree at most
$N-1$, so $A_t=A_{zz}/2$ and $A=F_P$. Equality of logarithmic derivatives
gives $(P/Q)'=0$, hence $P=Q$ by monicity. Likewise
$D\Psi_P[R]=-\partial_z(R/P)$ is zero only for $R=0$ by degree.
Commutation of heat with $\iota$ gives reflection. The realization and
forward pole dynamics are classical \cite{DeconinckKimuraSegur2007}.
\end{proof}

At a fixed time $T$, write $F_P(z,T)=\prod_{a=1}^{\ell}(z-\lambda_a)^{m_a}$
with distinct $\lambda_a$. Logarithmic differentiation and
Proposition~\ref{loc:prop:anytime-multiplicity} give
\[
 u_P(z,T)=-\sum_{a=1}^{\ell}\frac{m_a}{z-\lambda_a},\qquad
 \mu_P(T):=\sum_{a=1}^{\ell}\binom{m_a}{2}=\ord_{t=T}D_P(t).
\]
Thus the weighted fusion record
$\mathcal F(u_P):=\sum_{T:\,\mu_P(T)>0}\mu_P(T)[T]$ equals
$\mathcal T(P)$, with total multiplicity $M=\binom N2$ and bottleneck
distance $d_{\mathrm{time}}$. A fused spatial pole is simple with residue
$-m_a$; its temporal contribution is instead $\binom{m_a}{2}$.

\subsection{Pole-free field metrics and inverse pole-fusion transfer}
Let \(K\subset\mathcal P_N\) be nonempty and compact, let
\(E\subset\C\) be nonempty and compact, and let \(I\subset\R\) be a
nonempty compact interval.  Put
\[
 \|v\|_{E,I}:=\sup_{(z,t)\in E\times I}|v(z,t)|,
 \qquad
 \eta:=\min_{P\in K,\,(z,t)\in E\times I}|F_P(z,t)|.
\]

\begin{proposition}[Coefficient--field comparison]
\label{burg:prop:fieldmetric}
Assume \(\eta>0\).  Then some \(L<\infty\) satisfies
\[
 \|u_P-u_Q\|_{E,I}\le L\|P-Q\|_\infty,
 \qquad P,Q\in K.
\]
If \(E\) contains at least \(2N-2\) distinct points, then some \(c>0\)
also satisfies
\[
 c\|P-Q\|_\infty\le \|u_P-u_Q\|_{E,I}
 \le L\|P-Q\|_\infty,
 \qquad P,Q\in K.
\]
The node count is sufficient; no minimality is claimed.

If additionally \(K\) is \(\iota\)-invariant and \(E=-E\), define
\[
 d_{\mathcal B,\iota;E,I}(P,Q)
 :=\min\{\|u_P-u_Q\|_{E,I},\|u_P-u_{\iota Q}\|_{E,I}\}.
\]
Under the node condition,
\begin{equation}\label{burg:eq:fieldorbit}
 c\,d_\iota(P,Q)
 \le d_{\mathcal B,\iota;E,I}(P,Q)
 \le L\,d_\iota(P,Q).
\end{equation}
\end{proposition}
\begin{proof}
Heat linearity gives
\[
 \|F_P-F_Q\|_{E,I}+\|\partial_zF_P-\partial_zF_Q\|_{E,I}
 \le C\|P-Q\|_\infty.
\]
Together with \(|F_P|,|F_Q|\ge\eta\) and a compact bound for
\(|\partial_zF_Q|\), subtraction of logarithmic derivatives gives the upper
estimate.  For the reverse estimate choose \(t_0\in I\) and
\(2N-2\) distinct nodes in \(E\).  With
\(A=F_Q(\cdot,t_0)\) and \(S=F_P(\cdot,t_0)-F_Q(\cdot,t_0)\),
\[
 u_P-u_Q=\frac{A'S-AS'}{A(A+S)}.
\]
For $P\ne Q$, write $R=(P-Q)/\|P-Q\|_\infty$.
For $A=F_Q(\cdot,t_0)$, the linear map
$R\mapsto A'(e^{t_0\partial_z^2/2}R)-A(e^{t_0\partial_z^2/2}R)'$
is injective: its kernel would satisfy $e^{t_0\partial_z^2/2}R=cA$,
which forces $R=0$ by degree and heat invertibility.
Its outputs have degree at most $2N-3$, so evaluation at the chosen
$2N-2$ nodes remains injective. Compactness of $K$ times the coefficient
unit sphere gives a uniform positive evaluation bound.
The denominators are uniformly bounded above there; rescaling gives the lower bound.
Applying it to \(Q\) and \(\iota Q\) gives
\eqref{burg:eq:fieldorbit}.  The nodes test the target norm and are not
additional data.
\end{proof}

For $N\ge3$, Proposition~\ref{burg:prop:realization} and the weighted-record identification above give the polynomial inverse problem. The reconstruction procedure in Section~\ref{sec:triangular} generates all
compatible initial fields, with at most $2^{N-2}$ fields and $2^{N-3}$
reflection orbits. Theorem~\ref{thm:generic-recovery} gives generic uniqueness
of the normalized meromorphic evolution modulo $u(z,t)\mapsto-u(-z,t)$.
In intrinsic source coordinates, the coefficient encoding $\mathcal C_N$
of the fusion record has rank $N-1$ whenever
$\mathfrak r(P)=\sum_{T:\,\mu_P(T)\ge2}\mu_P(T)<h_N$ by
Theorem~\ref{rank:thm:persistence}; this mass is not the total weight $M$.
Tangent injectivity in Proposition~\ref{burg:prop:realization} makes this
precisely the same differential-rank statement for the normalized field class.

\begin{theorem}[Spacetime inversion from pole-fusion times]
\label{burg:thm:application}
Let $N\ge3$, let $P_0$ be a full-rank source, and let $E\times I$ be a
compact spacetime tube on which $F_{P_0}$ has no zero. There are a
neighborhood $U$ of $P_0$, contained in one local inverse branch, and
$C<\infty$ such that
\[
 \|u_P-u_Q\|_{E,I}\le C\,d_{\mathrm{time}}(P,Q),\qquad P,Q\in U.
\]
The data are the complete complex weighted fusion multisets. The estimate
is uniform on the specified finite time interval and does not cross a pole.
\end{theorem}
\begin{proof}
Shrink the source neighborhood from Corollary~\ref{metric:cor:local-inverse}
so that $K=\overline U$ is compact and remains uniformly pole-free on
$E\times I$. Compose the upper estimate of
Proposition~\ref{burg:prop:fieldmetric} on $K$ with that corollary.
\end{proof}

\begin{corollary}[Sharp pointed timing powers in a solution-field norm]
\label{burg:cor:fieldsharp}
Fix \(N\ge3\) and \(s\in\C\), and put \(P_s=K_N(\cdot,s)\).  Let \(I\subset\R\) be a nonempty
compact interval and let \(E=-E\) be compact with at least \(2N-2\) distinct
points.  Assume \(K_N(z,s+t)\ne0\) on \(E\times I\).  On a sufficiently
small invariant compact coefficient neighborhood of \(P_s\), with
\(\rho_s(P)=d_{\mathrm{time}}(P,P_s)\),
\[
 d_{\mathcal B,\iota;E,I}(P,P_s)\le C\rho_s(P),
\]
and on the fixed heat slice \(b_2(P)=Ms\),
\[
 d_{\mathcal B,\iota;E,I}(P,P_s)\le C'\rho_s(P)^{3/2}.
\]
The optimal pointed powers are respectively \(1\) and \(3/2\).  The latter
is pointed and slice-restricted, not an arbitrary-pair exponent.
\end{corollary}
\begin{proof}
On a smaller invariant neighborhood, Proposition~\ref{burg:prop:fieldmetric}
makes the two orbit distances bi-Lipschitz. Theorem~\ref{metric:thm:hermite-pointed}
therefore transfers both upper bounds and their sharpness.
\end{proof}

\subsection{Positive real flows: global stability and sharp decay}
Assume in this subsection that \(N=2n\ge4\) is even, and put
\[
 \mathcal P_N^+
 :=\{P\in\R[z]\cap\mathcal P_N:P(x)>0\text{ for every }x\in\R\}.
\]
For differences of normalized fields, define
\begin{equation}\label{burg:eq:globalfieldnorm}
 \|u_P-u_Q\|_{\mathcal X}
 :=\sup_{x\in\R,\,t\ge0}(1+x^2+t)^{3/2}
 |u_P(x,t)-u_Q(x,t)|.
\end{equation}
An individual field behaves like \(-N/x\) at spatial infinity and need not
have finite \(\mathcal X\)-norm; the finite object is the difference of two
fields with the same monic centered normalization.

\begin{theorem}[Global coefficient--trajectory equivalence]
\label{burg:thm:globalreal}
For every nonempty compact \(K\subset\mathcal P_N^+\), there are constants
\(0<c_K\le C_K<\infty\) such that
\[
 c_K\|P-Q\|_\infty
 \le \|u_P-u_Q\|_{\mathcal X}
 \le C_K\|P-Q\|_\infty,
 \qquad P,Q\in K.
\]
In particular, every \(u_P\) is a real smooth Burgers solution on
\(\R\times[0,\infty)\), and on \(K\) the coefficient topology is
bi-Lipschitz equivalent to the weighted whole-trajectory distance.
\end{theorem}
\begin{proof}
Uniform boundedness of the coefficients and monicity give, for some
\(m_K>0\),
\[
 P(x)\ge m_K(1+x^2)^n,
 \qquad P\in K,\quad x\in\R,
\]
using a common monic bound outside a fixed interval and the compact positive
minimum inside it.  For a standard Gaussian \(Z\), Jensen's inequality gives
\[
 F_P(x,t)=\mathbb E[P(x+\sqrt t\,Z)]
 \ge m_K(1+x^2+t)^n.
\]
Put \(S=1+x^2+t\).  Since \(R=P-Q\) has degree at most \(N-2\), the finite
heat-polynomial expansion yields
\[
 \begin{aligned}
 |F_P-F_Q|&\le C_K\|R\|_\infty S^{(N-2)/2},\\
 |\partial_xF_P-\partial_xF_Q|&\le C_K\|R\|_\infty S^{(N-3)/2},\\
 |\partial_xF_Q|&\le C_KS^{(N-1)/2}.
 \end{aligned}
\]
Subtraction of logarithmic derivatives therefore gives
\(|u_P-u_Q|\le C_K\|P-Q\|_\infty S^{-3/2}\).
For the reverse estimate apply Proposition~\ref{burg:prop:fieldmetric} with
\(I=\{0\}\) and any \(2N-2\) fixed real nodes.  Positivity and compactness
make its denominator bound uniform, and the resulting finite-node supremum
is bounded by \(\|u_P-u_Q\|_{\mathcal X}\).
\end{proof}

\begin{theorem}[Sharp long-time decay]\label{burg:thm:sharpdecay}
Let \(P,Q\in\mathcal P_N^+\).  For every fixed \(y\in\R\),
\[
 t^{3/2}(u_P-u_Q)(\sqrt t\,y,t)
 \longrightarrow
 -\bigl(b_2(P)-b_2(Q)\bigr)
 \partial_y\!\left(\frac{K_{N-2}(y)}{K_N(y)}\right)
 \qquad(t\to\infty),
\]
locally uniformly in \(y\).  If \(b_2(P)\ne b_2(Q)\), the limit is nonzero
for some \(y\), and no uniform estimate with weight
\((1+x^2+t)^{3/2+\varepsilon}\) can hold for that pair.
\end{theorem}
\begin{proof}
Parabolic homogeneity gives
\[
 \begin{aligned}
 t^{-N/2}F_P(\sqrt t\,y,t)
 &=K_N(y)+\sum_{j=2}^Nb_j(P)t^{-j/2}K_{N-j}(y),\\
 u_P(\sqrt t\,y,t)
 &=-t^{-1/2}\partial_y\log\!\left[
      t^{-N/2}F_P(\sqrt t\,y,t)\right].
 \end{aligned}
\]
Since even \(N\) gives \(K_N(y)=\mathbb E(y+Z)^N>0\), the expansion and its
derivative are locally uniform.  The first source-dependent term is
\(b_2t^{-1}\), yielding the limit.  As \(K_{N-2}/K_N\sim y^{-2}\), its
derivative is nonzero somewhere, where the field difference has a nonzero
\(t^{-3/2}\) leading term.
\end{proof}

The long-time exponent \(3/2\) is distinct from the pointed fixed-slice
power in Corollary~\ref{burg:cor:fieldsharp}.  Let \(\mathcal G_N\) be the
preimage of the good record set from Theorem~\ref{thm:generic-recovery}
after deleting the fixed and critical loci; it is a nonempty complex
Zariski-open source set with generic recovery and full rank.

The set $\mathcal G_N\cap\mathcal P_N^+$ is nonempty, relatively open,
and dense in $\mathcal P_N^+$ in the real coefficient topology.  Indeed,
$(z^2+1)^n$ makes the positive class nonempty, and the bounds
$P(x)\ge m_P(1+x^2)^n$ and
$|R(x)|\le C_N\|R\|_\infty(1+x^2)^{n-1}$ show that it is open.
A proper complex algebraic set cannot contain a real open set, so the
complement of $\mathcal G_N$ has empty interior in that class.

\begin{corollary}[Whole-trajectory inversion from collision times]
\label{burg:cor:globaltiming}
Let \(P_0\in\mathcal P_N^+\) be a full-rank source.  There are a real
coefficient neighborhood \(U\Subset\mathcal P_N^+\) of \(P_0\), contained in
one local inverse branch, and \(C<\infty\) such that
\[
 \|u_P-u_Q\|_{\mathcal X}
 \le C\,d_{\mathrm{time}}(P,Q),
 \qquad P,Q\in U.
\]
Thus the complete complex collision-time multiset, with multiplicity,
controls the whole real forward trajectory.  No uniform replacement of the
weight \(3/2\) by \(3/2+\varepsilon\) is possible on \(U\).
\end{corollary}
\begin{proof}
Choose the branch with compact closure in \(\mathcal P_N^+\) and compose
Corollary~\ref{metric:cor:local-inverse} with
Theorem~\ref{burg:thm:globalreal}.  Openness supplies pairs with different
\(b_2\), so Theorem~\ref{burg:thm:sharpdecay} gives sharpness.
\end{proof}

\begin{samepage}
These statements use the full complex record in a finite-dimensional
normalized rational class; they do not cover real-only, noisy, missing-event,
all-exceptional-fiber, or general Burgers data.
\par\end{samepage}


\begin{samepage}
\section*{Statements and Declarations}

\paragraph{Funding.}
This work was supported by the National Research Foundation of Korea (NRF),
funded by the Korean government (MSIT) [grant number RS-2026-25601245].

\paragraph{Competing interests.}
The author declares that there are no known competing financial interests or
personal relationships that could have appeared to influence the work
reported in this paper.

\paragraph{Data availability.}
Data sharing is not applicable to this article, as no new data were created
or analyzed in this theoretical study.

\paragraph{Generative AI statement.}
During the preparation of this manuscript, the author used \mbox{OpenAI's ChatGPT}
for language and LaTeX editing, organizational assistance, exploratory
mathematical suggestions, and preliminary checking. No AI output was treated
as authoritative or credited as authorship. The author independently verified
all statements, proofs, computations, and references and takes full
responsibility for the manuscript.

\end{samepage}

\appendix
\makeatletter
\def\app@section{}
\renewcommand\@seccntformat[1]{%
  \@ifundefined{app@#1}{\csname the#1\endcsname\quad}%
    {Appendix~\csname the#1\endcsname.\quad}}
\makeatother
\section{Parabolic scaling, collision variation, and repeated-record regularity}\label{app:local-rank}

The inputs below support the rank proof in Theorem~\ref{rank:thm:persistence}: the resultant bound, collision-time variation, and common-factor classification.

\subsection{Heat polynomials and parabolic scaling}\label{loc:app:parabolic}

Recall that the heat polynomials are
\begin{equation}\label{loc:eq:Kexplicit}
 K_n(z,t)=e^{\frac t2\partial_z^2}z^n
 =\sum_{k=0}^{\lfloor n/2\rfloor}
   \frac{n!}{2^k k!(n-2k)!}\,t^kz^{n-2k},
 \qquad K_n(x):=K_n(x,1).
\end{equation}
\begin{lemma}[Basic properties of the heat polynomials]
\label{loc:lem:basic-heat-polynomials}
For $n\ge1$, the heat polynomials satisfy
\begin{equation}\label{loc:eq:K-basic}
 \partial_zK_n=nK_{n-1},
 \qquad
 K_n=zK_{n-1}+(n-1)tK_{n-2}\quad(n\ge2),
\end{equation}
and
\begin{equation}\label{loc:eq:K-parity}
 K_n(-z,t)=(-1)^nK_n(z,t).
\end{equation}
Moreover, $K_n(x)$ has only simple zeros.
\end{lemma}

\begin{proof}
The identities follow from \eqref{loc:eq:Kexplicit}. A common zero of
$K_n$ and $K_n'=nK_{n-1}$ would propagate through the recurrence to
$K_0=1$, which is impossible.
\end{proof}

For $s\ne0$, compactify $t=\infty$ by
\[
 G_{\mathbf b}(x,s):=s^NF_{\mathbf b}(x/s,s^{-2}).
\]
The expansion \eqref{loc:eq:Kexplicit} gives its polynomial extension
\begin{equation}\label{loc:eq:G}
 G_{\mathbf b}(x,s)=K_N(x)+\sum_{m=2}^Nb_ms^mK_{N-m}(x).
\end{equation}
Scaling the spatial roots gives
\[
 \Disc_x G_{\mathbf b}(\cdot,s)=s^{2M}D_{\mathbf b}(s^{-2}).
\]
At $s=0$ the left side is $\kappa_N=\Disc_xK_N\ne0$; therefore
$\deg_tD_{\mathbf b}=M$ with leading coefficient $\kappa_N$.
This proves the degree and leading coefficient used in Section~\ref{sec:setup};
the grading $\wt(c_r)=2r$ follows from \eqref{eq:parabolic-equivariance}.

The simple time-one zeros also give the factorization
\[
 K_m(z,t)=z^{m\bmod 2}\prod_{j=1}^{\lfloor m/2\rfloor}(z^2-\varrho_j^2t),
\]
where one nonzero $\varrho_j$ is chosen from each opposite pair.  All displayed
factors are distinct and irreducible in $\C[z,t]$.

\subsection{Parabolic degrees and the resultant bound}

For $A(z,t)=\sum a_{ij}z^it^j\ne0$, define
\[
 \pdeg A:=\max\{i+2j:a_{ij}\ne0\},\qquad
 A^\sharp:=\sum_{i+2j=\pdeg A}a_{ij}z^it^j.
\]
We set $\pdeg0=-\infty$ when needed.

\begin{lemma}[Parabolic resultant-degree bound]\label{loc:lem:resbound}
Let $A,B\in\C[z,t]\setminus\{0\}$, and let $r,s\in\mathbb Z_{\ge0}$ satisfy
\[
 \pdeg A\le r,\qquad \pdeg B\le s.
\]
Then either $\Res_z(A,B)$ vanishes identically or
\[
 \deg_t \Res_z(A,B)\le\left\lfloor\frac{rs}{2}\right\rfloor.
\]
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{loc:lem:resbound}]
Assume the resultant is nonzero and put $p=\deg_z A\le r$,
$q=\deg_z B\le s$. Under $z=\sigma x$, $t=\sigma^2$, the two
coefficient lists have $\sigma$-degrees at most $r,s$.
Sylvester bihomogeneity, of degrees $q,p$ in those lists, and the
change-of-variable identity give
\[
 \begin{aligned}
 \deg_\sigma\Res_x(A(\sigma x,\sigma^2),B(\sigma x,\sigma^2))
 &\le qr+ps,\\
 \Res_x(A(\sigma x,\sigma^2),B(\sigma x,\sigma^2))
 &=\sigma^{pq}\Res_z(A(z,\sigma^2),B(z,\sigma^2)).
 \end{aligned}
\]
Consequently
\[
 2\deg_t\Res_z(A,B)\le qr+ps-pq
 =rs-(r-p)(s-q)\le rs,
\]
which proves the integer bound.
\end{proof}

\subsection{Simple collision multiplicity and variation}

\begin{proposition}[Collision multiplicity at an arbitrary time]
\label{loc:prop:anytime-multiplicity}
Fix $P_{\mathbf b}\in\mathcal P_N$ and $T\in\C$.  Suppose that
$a_1,\ldots,a_s$ are the distinct roots of $F_{\mathbf b}(\cdot,T)$, with
multiplicities $m_1,\ldots,m_s$.  Then
\begin{equation}\label{loc:eq:anytime-multiplicity}
 \operatorname{ord}_{t=T}D_{\mathbf b}(t)
 =\sum_{\nu=1}^s\binom{m_\nu}{2}.
\end{equation}
Consequently, $T$ is a simple zero of $D_{\mathbf b}$ if and only if
$F_{\mathbf b}(\cdot,T)$ has exactly one double root and every other root is simple.
A zero of $D_{\mathbf b}$ is repeated if and only if either one root has multiplicity
at least three or at least two distinct roots are multiple.
\end{proposition}

\begin{proof}
Set $P_T=F_{\mathbf b}(\cdot,T)$ and $\tau=t-T$.
The semigroup identity gives $D_{\mathbf b}(T+\tau)=D_{P_T}(\tau)$.
Near a root $a$ of multiplicity $m$, write $P_T(z)=(z-a)^mh(z)$,
$h(a)\ne0$, and put $\tau=\varepsilon^2$, $z=a+\varepsilon\xi$.
Then
\[
 \varepsilon^{-m}F_{P_T}(a+\varepsilon\xi,\varepsilon^2)
 =e^{\partial_\xi^2/2}\!\left(\xi^mh(a+\varepsilon\xi)\right)
 \longrightarrow h(a)K_m(\xi,1).
\]
This is a polynomial identity with locally uniform limit. The $m$ zeros
$\zeta_{m,k}$, $1\le k\le m$, of $K_m(\cdot,1)$ are simple by
Lemma~\ref{loc:lem:basic-heat-polynomials}; the implicit-function theorem
labels the cluster as $z_k=a+\varepsilon(\zeta_{m,k}+O(\varepsilon))$.
Its squared Vandermonde has order $m(m-1)$ in $\varepsilon$, with
nonzero leading coefficient. Differences between distinct clusters
tend to nonzero constants, so
\[
 D_{P_T}(\varepsilon^2)
 =\varepsilon^{2\sum_\nu\binom{m_\nu}{2}}U(\varepsilon),
 \qquad U(0)\ne0,
\]
with $U$ holomorphic. The $\varepsilon$-order of the polynomial on the left is twice its
$\tau$-order, proving
\eqref{loc:eq:anytime-multiplicity}. The remaining assertions follow
from $\binom22=1$ and $\binom m2\ge3$ for $m\ge3$.
\end{proof}

We call a simple zero of $D_{\mathbf b}$ a \emph{simple collision time}.
The next formula differentiates the corresponding double-root equations.

\begin{proposition}[Holomorphic continuation of an exact double root]
\label{loc:prop:simple-stability}
Suppose
\[
 F_{\mathbf b^0}(a^0,T^0)=(F_{\mathbf b^0})_z(a^0,T^0)=0,
 \qquad (F_{\mathbf b^0})_{zz}(a^0,T^0)\ne0.
\]
The pair $(a^0,T^0)$ has a unique local holomorphic continuation
$(a(\mathbf b),T(\mathbf b))$ solving $F_{\mathbf b}=(F_{\mathbf b})_z=0$
in sufficiently small spatial and temporal neighborhoods.
For a perturbation $Q_0\in\C[z]_{\le N-2}$ and
$Q(z,t)=e^{t\partial_z^2/2}Q_0(z)$, its time variation is
\begin{equation}\label{loc:eq:time-variation}
 DT_{\mathbf b^0}[Q_0]
 =-\frac{2Q(a^0,T^0)}{(F_{\mathbf b^0})_{zz}(a^0,T^0)}.
\end{equation}
In particular, if all roots of $D_{\mathbf b^0}$ are simple, the full list of
collision times and collision points admits a local holomorphic labeling.
\end{proposition}

\begin{proof}
The $(z,t)$ Jacobian determinant of $(F_{\mathbf b},(F_{\mathbf b})_z)$
is $-\tfrac12(F_{\mathbf b^0})_{zz}^2\ne0$ at the base point.  The
holomorphic implicit-function theorem gives the local continuation.
Differentiating its first equation gives
$Q+\tfrac12(F_{\mathbf b^0})_{zz}DT[Q_0]=0$, proving
\eqref{loc:eq:time-variation}.  For a squarefree record, apply this at the
unique double root in each of disjoint time neighborhoods.
\end{proof}

\subsection{Nonconsecutive heat polynomials and reflection}

\begin{lemma}[Heat-polynomial gcd]\label{rank:lem:heat-gcd}
For distinct \(m,n\ge0\), up to nonzero constants,
\[
 \gcd_{\C[z,t]}(K_m,K_n)=
 \begin{cases}z,&m,n\text{ both odd},\\1,&\text{otherwise}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
By the factorization in Section~\ref{loc:app:parabolic}, a common
quadratic factor gives a common nonzero time-one zero. Let
\(\mathrm H_j\) and \(\operatorname{He}_j\) denote the physicists' and
probabilists' Hermite polynomials, respectively.  Then
\[
 \operatorname{He}_j(x)=2^{-j/2}\mathrm H_j(x/\sqrt2),
 \qquad K_j(z,1)=\ii^{-j}\operatorname{He}_j(\ii z).
\]
The cases \(j=0,1\) are immediate.  Schur's irreducibility of
\(\mathrm H_{2r}\) and \(\mathrm H_{2r+1}/x\), recorded in
\cite[Introduction]{LaishramShorey2016}, excludes a common nonzero root
unless the corresponding rational polynomials are associates.  The only
equal-degree pair has monic \(x^{2r-2}\)-coefficients
\(-{(2r)(2r-1)}/4\) and \(-{(2r+1)(2r)}/4\), so it is not associate.
Only the common odd factor \(z\) remains.
\end{proof}

\begin{lemma}[Common polar factors force reflection]
\label{rank:lem:reflection}
For \(0\ne Q_0\) of degree \(q\le N-2\), every common monic divisor of
\((F_P)_z\) and \(Q=e^{\frac t2\partial_z^2}Q_0\) has parabolic degree at
most one.  A nonconstant one occurs only when \(N\) is even and
\(P\in\operatorname{Fix}(\iota)\), and is then \(z\).
\end{lemma}
\begin{proof}
Its top parabolic part divides \(K_{N-1}\) and \(K_q\), so
Lemma~\ref{rank:lem:heat-gcd} leaves only \(z-a\).  From
\[
 0=(F_P)_z(a,t)=\sum_{k\ge0}\frac{t^k}{2^kk!}P^{(2k+1)}(a)
\]
all odd derivatives vanish at \(a\); hence \(P\) is even about \(a\),
\(N\) is even, and centering forces \(a=0\).
\end{proof}

\subsection{Fixed-locus discriminants}

\begin{proposition}[Fixed-locus discriminants]\label{rank:prop:fixed-locus}
For \(P\in\operatorname{Fix}(\iota)\), write \(F_P=G(z^2,t)\) when
\(N=2n\) and \(F_P=zG(z^2,t)\) when \(N=2n+1\).  Then
\begin{align*}
 D_P&=4^n(-1)^nG(0,t)(\Disc_yG)^2 &&(N=2n),\\
 D_P&=4^n(-1)^nG(0,t)^3(\Disc_yG)^2 &&(N=2n+1).
\end{align*}
Thus \(\mathfrak r(P)=M\) in odd degree,
\(\mathfrak r(P)\ge N(N-2)/2\) in even degree, and every fixed source is
critical for \(N\ge3\).
\end{proposition}
\begin{proof}
For roots \(y_j=s_j^2\) of \(G\), each pair \(\{s_j,-s_j\}\) contributes
\(4y_j\), different pairs contribute \((y_i-y_j)^4\), and the extra zero in
odd degree contributes \(y_j^2\). Polynomial continuation gives both formulas.
The mass bounds follow directly from Proposition~\ref{loc:prop:anytime-multiplicity}:
a simple time has a unique double root, which symmetry forces to be $0$.
In odd degree, the multiplicity at $0$ is odd, so there are no simple times.
In degree $2n$, such times are zeros of
$F_P(0,t)$, a polynomial of exact degree $n$ with leading coefficient
$(2n)!/(2^nn!)$. Thus $\mathfrak r(P)\ge M-n=N(N-2)/2$.
Finally, $\mathcal C_N\circ\iota=\mathcal C_N$ kills the nonzero
anti-invariant $b_3$-direction at a fixed source.
\end{proof}

For completeness, a centered quartic two-double event cannot be the only
repeated time.  Starting from \((z^2-a^2)^2\) with \(a\ne0\), write
\(p(\tau)=6\tau-2a^2\) and
\(q(\tau)=3\tau^2-2a^2\tau+a^4\).  Since
\(p(\tau)^2-4q(\tau)=8\tau(3\tau-2a^2)\), the discriminant has distinct
repeated zeros at \(0\) and \(2a^2/3\).


\section{Calibration fibers for generic recovery}\label{app:calibration}

\begin{proof}[Proof of Proposition~\ref{prop:calibration}]
\noindent\emph{Fiber identification.}
For odd $N$ and $\eta\ne0$, the source $z^N+\eta$ has $c_r=0$ for $r<N$.
Since $c_1=b_2$, every competing source is on the heat slice. The hierarchy
\eqref{tri:eq:triangle} forces $b_3=\cdots=b_{N-1}=0$ and $b_N^2=\eta^2$.
Thus the fiber is exactly $\{z^N+\eta,z^N-\eta\}$.

For even $N\ge4$ and $c\eta\ne0$, the same hierarchy for $z^N+cz+\eta$
forces $b_2=\cdots=b_{N-2}=0$, $b_{N-1}^2=c^2$ and $b_N^2=\eta^2$.
Indeed, the only monomials in the last two variables of weights $2(N-1)$
and $2N$ are their respective squares.
For a monic trinomial one has
\begin{equation}\label{cal:eq:trinomial}
 \Disc(z^N+\alpha z+\beta)=(-1)^M
 \bigl(N^N\beta^{N-1}+(-1)^{N-1}(N-1)^{N-1}\alpha^N\bigr).
\end{equation}
To see this, its critical points satisfy $a^{N-1}=-\alpha/N$ and its
critical values are $\beta+(N-1)\alpha a/N$; take their product.
For even $N$, equality of the time-zero discriminants fixes the sign of
$b_N$. Both signs of $b_{N-1}$ occur by half-turn invariance, so the fiber
is exactly $\{z^N+cz+\eta,z^N-cz+\eta\}$.

\smallskip\noindent\emph{Critical values.}
Write $K_N(x)=\ii^{-N}\operatorname{He}_N(\ii x)$ and put $p=\operatorname{He}_N$.
The roots of $p'=N\operatorname{He}_{N-1}$ are simple and real
\cite[Theorem~3.3.1]{Szego}, and $p''-xp'+Np=0$.
The identity $(p'^2+Np^2)'=2x(p')^2$ implies that $|p|$ strictly increases
along the nonnegative critical points. Their values are nonzero, since
$p,p'$ are coprime. By oddness, for odd $N$ all critical values of $K_N$ are
distinct, and their squares are distinct after selecting one point from
each opposite pair. For even $N$, the values at $0$ and at one point from
each nonzero opposite pair are nonzero and pairwise distinct.

\smallskip\noindent\emph{Odd regularity.}
For $N=2r+1$, let $v_j$ be the critical values at these pair representatives.
Parabolic scaling and the critical-value product give
\[
 D_{z^N+\eta}(t)=(-1)^MN^N\prod_{j=1}^r(\eta^2-v_j^2t^N).
\]
For every $\eta\ne0$ the factors have simple nonzero roots and are pairwise
coprime. The record is squarefree, giving full rank by
Theorem~\ref{thm:squarefree-rank}.

\smallskip\noindent\emph{Even regularity.}
Fix $\eta\ne0$ and $N=2n$. Put $v_0=K_N(0,1)$ and let
$v_1,\ldots,v_{n-1}$ be the other representative critical values. At $c=0$,
\[
 D_{z^N+\eta}(t)=(-1)^MN^N(\eta+v_0t^n)
                         \prod_{j=1}^{n-1}(\eta+v_jt^n)^2.
\]
There are $n$ simple times with one double root at $0$, and $n(n-1)$
double times with exactly two double roots $\{a,-a\}$, $a\ne0$.
All times are nonzero. For $F_{c,\eta}=K_N+cz+\eta$, the identity
$t(K_N)_{zz}+z(K_N)_z=NK_N$ yields $(F_{0,\eta})_{zz}(a,T)=-N\eta/T\ne0$.
Continuing each spatial double root by Proposition~\ref{loc:prop:simple-stability}
gives the time derivatives with respect to $c$:
\[
 T_a'(0)=-\frac{2a}{(F_{0,\eta})_{zz}(a,T)},\qquad
 T_{-a}'(0)=\frac{2a}{(F_{0,\eta})_{zz}(a,T)}.
\]
Thus each pair splits for every sufficiently small $c\ne0$. The initially
simple times remain simple, and disjoint neighborhoods separate distinct
base times. The $n+2n(n-1)=M$ distinct times exhaust the record degree.
Hence the perturbed record is squarefree and both sources in the identified
fiber have full rank. This proves the proposition in both parities.
\end{proof}

\section*{Note added on 22 December 2026}
The mathematical content of this preprint is that of the author manuscript
prepared on 13 October 2026. We record its relation to work released in
December. Schubr \cite[Theorem~1.1]{Schubr2026} proves the classification of
monic complex polynomials with collinear collision times, and attributes the
earlier real-polynomial case to Koide \cite{Koide2026}.
For $N\ge3$, the complex classification is a direct consequence of
Theorems~\ref{tri:thm:triangle} and \ref{metric:thm:radius} of the October
manuscript. Indeed, translate the polynomial in space to make it centered
and pass to the heat slice $Q$ in \eqref{tri:eq:slice}. Its collision times
$\tau_i$ satisfy $\sum_i\tau_i=\sum_i\tau_i^2=0$ by the vanishing of $c_1(Q)$
and $c_2(Q)$ and Newton's identities. If they are collinear, their mean is
zero, so they lie on a line through the origin. Writing
$\tau_i=e^{\ii\theta}r_i$ with $r_i\in\R$ gives $\sum_i r_i^2=0$; hence each
$\tau_i=0$. By Theorem~\ref{metric:thm:radius}, $Q=z^N$, and undoing the heat
and space translations gives a translated Hermite profile. The converse
follows from the heat evolution of $z^N$; for $N=2$ it follows directly from
the centered quadratic formula. Schubr uses the opposite sign for the heat
time, which does not affect this equivalence. The note makes this implication
explicit; it is not a claim of prior public announcement of the classification.

{\fontsize{9}{11}\selectfont

}

\end{document}